\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Polynomial inverse theorems for the Gowers norms over prime fields of high characteristic},
pdfsubject={A dimension-uniform induction from the polynomial inverse theorem for the third Gowers norm},
pdfkeywords={Gowers norms, inverse theorem, partition rank, polynomial phases}}
\newcommand{\F}{\mathbb F_p}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}

\newcommand{\prk}{\operatorname{pr}}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\e}{e_p}
\newcommand{\Df}{\mathsf D}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\title{Polynomial inverse theorems for the Gowers norms\\
over prime fields of high characteristic}
\author{}
\date{Research manuscript\enspace$\cdot$\enspace December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $s\ge3$ and let $p>s-1$ be prime. A complex function on $\mathbb F_p^n$
bounded by one with $U^s$-norm at least $\delta$ correlates with a classical
polynomial phase of degree at most $s-1$ by at least
$c_{p,s}\delta^{C_{p,s}}$, uniformly in $n$. We give an induction from
the polynomial inverse theorem for $U^3$. Its tensor estimate gives
$O_{p,d}(r)$ common proper factors for a linear space of $d$-linear forms
whose members have partition rank at most $r$. To prove this estimate,
we distinguish a single variable and estimate the coefficients of generators
of maximal degree involving that variable. In each partition product a
factor omits the distinguished variable. This permits induction on the
maximal marked degree even when the two factors of a product have equal
degree. The resulting interpolation over $\mathbb F_p$ preserves rank
and logarithmic density bounds of order $1+\log_p(1/\delta)$ in the
passage from derivatives to a single polynomial phase.
\end{abstract}
\setcounter{tocdepth}{1}\tableofcontents

\section{Statement and proof strategy}
Use $F=\mathbb F_p$, normalized averages, and
$e_p(t)=\exp(2\pi i t/p)$. Write $\Delta_hf(x)=f(x+h)\overline{f(x)}$,
so $\|f\|_{U^s}^{2^s}=\mathbb E_{x,h_1,\dots,h_s}
\Delta_{h_1}\cdots\Delta_{h_s}f(x)$. All unqualified vector spaces
are finite-dimensional over $F$.
\begin{theorem}\label{main}
Let $s\ge3$ be an integer and let $p>s-1$ be prime. There are
$c_{p,s},C_{p,s}>0$ such that for every $n\ge0$, $0<\delta\le1$ and
$f:F^n\to\mathbb C$ with $|f|\le1$ and $\|f\|_{U^s}\ge\delta$,
some classical polynomial $P:F^n\to F$ of total degree at most $s-1$
satisfies
\[
             \left|\mathbb E_x f(x)e_p(-P(x))\right|
                    \ge c_{p,s}\delta^{C_{p,s}} .
\]
\end{theorem}
A classical polynomial here is represented by an ordinary polynomial
in $n$ coordinates over $F$. The induction starts with the following
result of Gowers, Green, Manners and Tao \cite[Corollary~1.2]{GGMT}.
For each odd $p$ there are $c_{p,3},C_{p,3}>0$ such that for
$|u|\le1$ and $\|u\|_{U^3}\ge\eta$ there is a quadratic phase
with correlation at least $c_{p,3}\eta^{C_{p,3}}$.
Their statement for $0<\eta\le1/2$ gives the stated range
$0<\eta\le1$ by using $\min(\eta,1/2)$ and decreasing $c_{p,3}$.
This is the only scalar inverse theorem taken as input.

\begin{proposition}[The induction on the norm]\label{scalarstep}
Let $s\ge4$ and $p>s-1$. Assume Theorem~\ref{main} at order $s-1$
with constants $c_{p,s-1},C_{p,s-1}$. There is a constant
$A=A(p,s,c_{p,s-1},C_{p,s-1})\ge1$ such that for every $f$ as in
Theorem~\ref{main} one can find $Q$ of degree at most $s-1$ with
\[
 \|f e_p(-Q)\|_{U^{s-1}}\ge p^{-A(1+\log_p(1/\delta))}.
\]
For $0<c_{p,s-1}\le1$ one may take
$A=D_{p,s}(1+C_{p,s-1}+\log_p(1/c_{p,s-1}))$ with a sufficiently
large $D_{p,s}$ depending only on $p,s$. In particular one can take
$c_{p,s}=c_{p,s-1}p^{-A C_{p,s-1}}$ and $C_{p,s}=A C_{p,s-1}$.
\end{proposition}

The norm identity
$\|f\|_{U^s}^{2^s}=\mathbb E_h\|\Delta_h f\|_{U^{s-1}}^{2^{s-1}}$
starts the proof. The induction hypothesis finds phase polynomials
$Q_h$ for many derivatives. Their top differences $T_h=D^{s-2}Q_h$
are symmetric multilinear forms. A Cauchy--Schwarz argument gives
many additive quadruples of $h$ on which the defect of this table
has partition rank $O_{p,s}(1+\log_p(1/\delta))$. To recover a
single $Q$, we fit $T_h$ by an affine function of $h$ up to errors
of this same rank, then symmetrize and integrate. Section~\ref{scalarproof}
proves each of these implications. The main tensor question is how to
make each quadruple defect vanish on test inputs while retaining enough
common information about the inputs for an affine fit. Sections~\ref{coordinates}--\ref{chart}
answer it by common factors and simultaneous interpolation.

\subsection{The two tensor estimates}
For physical slots $I\subseteq[d]=\{1,\ldots,d\}$ let
$W_I=\bigotimes_{i\in I}X_i^*$ be the space of multilinear forms.
A partition product on $I$ is a product of two forms on nonempty
complementary subsets. Write $\operatorname{pr}$ for the least
number of these products representing a tensor. The bias of a
multilinear scalar form $T$ is $b(T)=\mathbb E e_p(T)$; averaging
in one slot makes it a zero-contraction probability.
Write $\operatorname{ar}(T)=-\log_p b(T)$. For a list $B$ of forms
of specified supports, $(B)_I$ is the span of their products with
arbitrary forms on the complementary slots inside $I$. A tensor
belongs to that ideal if it belongs to this span on its support.
Relative partition rank on $I$ is minimum ordinary partition rank
modulo $(B)_I$. Whenever physical spaces are restricted, their sum
of codimensions counts the number of unary forms needed to lift
back. Indeed, for $Y_i\le X_i$ let $K_i\le X_i^*$ be its annihilator.
The kernel of restriction $W_I\to\bigotimes_{i\in I}Y_i^*$ is
$\sum_{i\in I}K_i\otimes W_{I\setminus\{i\}}$, by taking a
complement to each $K_i$. Grouping by a basis of each $K_i$ costs at
most $\sum_i\operatorname{codim}Y_i$ partition products when
$|I|\ge2$. An extra pencil parameter or coefficient index always has its
own specified role; common generators for a pencil cannot use its
parameter slot.

\begin{theorem}[Common physical factors]\label{pencil}
Fix $2\le d<p$ and $p\ge5$. For a linear map
$T:\Lambda\to W_{[d]}$ there are $O_{p,d}(\mathbb E_{a}\operatorname{pr}T_a)$
fixed forms on nonempty proper subsets of $[d]$ whose ideal contains
the whole image. Here and below the pencil parameter $a$ is uniform when no measure is specified. Further, suppose $K$ is any random subspace of a
$b$-dimensional ambient label space $\Lambda$ and every $T_a$ for
$a\in K$ has rank at most $r$ almost surely. For one fixed list
of $O_{p,d}(1+r)$ proper physical factors, $T(K)$ lies in its ideal
with probability at least $p^{-O_{p,d}(1+b)}$.
\end{theorem}
Call these conclusions $\mathrm{Det}_d$ and $\mathrm{Ran}_d$.
We prove the following relative form at the same time. Starting with
an ideal generated on nonempty proper supports, a pencil of maximum relative rank $r$ can be captured
by adjoining $O_{p,d}(r)$ ordinary generators and regularizing the
enlarged fixed lists. Additional generators and unary restrictions
during regularization are charged to directions permanently expressed
in strictly smaller degrees. In particular, for a sufficiently
strong original list on its unary kernel the total new cost relative
to that list is $O_{p,d}(r)$. Section~\ref{pack} proves the accounting
that permits the use of this assertion inside a higher-order cleanup.

The other induction assertion is in terms of the polynomial ring on
$\bigoplus X_i$, multigraded by degrees in the individual slots. We use
only degrees with each coordinate zero or one. A list has \emph{free
coordinates through these degrees} if, on choosing homogeneous linear
representatives for the quotient by its ideal, the formal monomials in
the listed forms times the chosen representatives give a unique
expansion in each such degree. On a support $I$ of size at least two,
the list has slope $L_I$ when every $t$-dimensional subspace of its
formal labels, $t>0$, contains a linear combination of relative
partition rank $>L_I t$ modulo the listed proper subgrades of $I$.
Unary lists are independent and may be imposed as coordinate
restrictions. A strong list has slopes above specified fixed
thresholds. Thresholds in this paper may depend on $p,d$, never on
the dimensions of the spaces or lists.
\begin{theorem}[Square-free polynomial coordinates]\label{algebra}
In every fixed $d<p$ with $p\ge5$, a sufficiently strong list on
the proper supports has free coordinates through every square-free
degree on $[d]$. More quantitatively, choose a slot $j$, call forms
missing $j$ scalar, and suppose $h\ge2$ is the maximum degree of a
form involving $j$, with $h<d$. Let $H$ be the forms of that marked
degree, $S$ all scalar forms, and $V$ the other marked forms.
Each $H_i$ is indexed in a basis of its support grade, and $P_i$ is an arbitrary multilinear form on the complementary slots. If $\sum H_iP_i\in (S,V)+E$ on an initial product restriction of
codimension $c_0$ with $\operatorname{pr}E=w$, then the tuples
$(P_i)$, grouped by their native support, have total partition rank
on that restricted product, modulo the restricted scalar ideal on their complementary slots, at most
\[
                  O_{p,d}\left(w+c_0\sum_I L_I^{-1}\right).
\]
A tuple rank here is a partition rank on the coefficient index and
the complementary physical slots. The estimate applies with any
number of original scalar generators up to degree $d-1$.
\end{theorem}

\subsection{Order of proof and external inputs}
At arity $d$, assuming the assertions at smaller arities, first prove
Theorem~\ref{algebra} by induction on $h$. Next prove
Theorem~\ref{pencil} at arity $d$ from square-free freeness and the
smaller-arity pencil and interpolation results. Finally construct
the arity-$d$ interpolation from $\mathrm{Ran}_2,\ldots,\mathrm{Ran}_d$.
Section~\ref{chart} proves this implication separately so that its
use at smaller arities is explicit. In particular the order-$d$
algebra never invokes capture or interpolation at order $d$.
The scalar step uses interpolation at $d=s-3$. In particular each
use of the partition-rank comparison is for a form with at least two
variables, and every interpolation degree satisfies $d<p$. In the
coefficient proof a tuple with just one complementary physical variable
is an ordinary matrix on that variable and the coefficient index.
When the physical complement is empty we keep one evaluation variable
uncontracted and use matrix rank there. This endpoint is treated in
Section~\ref{coeffstep}.

\paragraph{Other inputs.} Two external results enter the induction. Chen--Ye, Theorem~1.1
\cite{CY}, gives $\operatorname{ar}(T)\le\operatorname{pr}(T)\le
C_a\operatorname{ar}(T)$ for scalar $a$-linear forms over any finite
field, $a\ge2$. The graph form of polynomial Freiman--Ruzsa in
Mili\'cevi\'c, Theorem~9 \cite{MIL}, says that if
$\phi:H\subset G\to W$ respects $\eta|G|^3$ internal additive
quadruples, it agrees with a global affine map on
$\gg_p\eta^{O_p(1)}|G|$ labels of $H$; $G,W$ are arbitrary
finite-dimensional $F$-spaces. We also need the following matrix stability result, proved in
Appendices~\ref{app:mean} and~\ref{app:pencils}.
For a matrix table $M(a;u_1,\ldots,u_l)$ with $a$ in a finite
$F$-space, exactly multilinear in its $l$ side variables and arbitrary
in $a$, there is a table $L$ also linear in $a$, preserving the
other multilinearities, with
\[
 \mathbb E_{a,u}\operatorname{rank}(M(a;u)-L(a;u))
 \le C_{p,l}\mathbb E_{a,b,u}\operatorname{rank}
       (M(a;u)+M(b;u)-M(a+b;u)).
\]
The matrices may be rectangular of any size. At scalar order $s$ this
estimate is used over $F$ with $p\ge5$ and $0\le l\le s-4$. The
appendix proofs are adapted from the fifth-order draft \cite{D5}.
The lower-order versions of the tensor and scalar arguments grew
out of the companion manuscripts \cite{U8,U9}.

\section{The starting arities and square-free coordinate rings}\label{start}
At arity one any independent list of linear forms can be extended to
a basis. At arity two the only proper generators are unary, so the
coordinate assertion holds. For $r$ unary equations on a single slot, let $A$ be their linear
evaluation map and choose $r+3$ independent uniform public draws.
With probability at least $1-p^{-3}$ they span the image after
evaluation, by the union bound over nonzero functionals on
$\operatorname{im}A$. On success take a linear section $N$ of $A$
in their span. The projection $x\mapsto x-NAx$ kills all equations
and changes a tested matrix by rank at most $r$. Joint sampling
of any fixed number of these corrected points is dominated by the
unconditioned public lists and one uniform vector in their span per
query, with cost $p^{O(1+r)}$. Use identity when $r=0$.

\paragraph{Two slots.}
For any linear matrix pencil of maximum numerical rank $v$, its generic numerical rank $g$ over a rational function field is at most $pv/(p-1)$. Indeed, at each base label a nonzero generic $g$-minor has multiplicity at least $g-v$ (put the specialized matrix into numerical rank normal form before expanding the determinant). The multiplicity Schwartz--Zippel bound gives average multiplicity at most $g/p$. The latter bound follows by induction on variables using the leading coefficient in the last variable and summing univariate root orders; it also holds when the minor's degree is greater than $p$. Choose an actual label $a$ of maximum rank $v_0\le v$ and use $g\le pv_0/(p-1)$. Quotient by its row and column spaces. A surviving nonzero generic minor of order $q$ would augment to a nonzero $(v_0+q)$-minor of $tT_a+T_x$ by the coefficient of $t^{v_0}$, so the new maximum is $\le g-v_0\le v/(p-1)$. Row and column cost is $2v$ and one image label specifies both spaces. This works directly in the quotients from previous steps. For $p\ge3$ it gives the halving used below. Iteration and the hidden-subspace argument in Section~\ref{pack} use just this one-label halving. In particular a matrix space of maximum rank $R$ vanishes on fixed left and right restrictions of total codimension $O_p(R)$. A random subspace of maximum rank $R$ in a fixed $b$-dimensional pencil vanishes on one such pair of total codimension $O_p(1+R)$ with probability $p^{-O_p(1+b)}$.

\paragraph{The square-free syzygy criterion.}
Write $R=\operatorname{Sym}(\bigoplus_i X_i^*)$ and let
$A=F[y_1,\ldots,y_b]$ act on $R$ by $y_i\mapsto g_i$, with the
support multidegree of $g_i$ assigned to $y_i$. All degrees considered
belong to the coordinatewise downset of $(1,\ldots,1)$.
Choose homogeneous lifts $E\subset R$ of a vector-space basis of
$R/(g)$. The multiplication map $A\otimes_F\langle E\rangle\to R$
is onto by induction on degree. With $N$ its kernel, the exact
sequence obtained by tensoring with $A/A_+=F$ identifies
$N/A_+N$ with $\operatorname{Tor}_1^A(F,R)$, since the free source
modulo $A_+$ maps isomorphically to $R/(g)$. The polynomial-ring
Koszul resolution computes the latter group as first syzygies
$\sum_i g_i a_i=0$ modulo sums of the relations with entries
$g_k b,-g_i b$ in positions $i,k$. If this homology vanishes in the downset
then $N$ is zero there: otherwise take a nonzero homogeneous element
in a least total degree, so it cannot come from $A_+N$.
Conversely the resulting coordinate expansions turn the Koszul
complex in those degrees into the corresponding pieces of a direct
sum of copies of the polynomial-ring complex. This gives the
syzygy criterion in both directions. In particular powers of the
coordinate ideal and ideals generated by sublists have their ordinary
monomial descriptions in those degrees. For disjoint sublists $O,N'$
this gives $(O)\cap(N')=(O)(N')$ there. On grouping one basis
variable for each support in a square-free monomial, its coefficient
class modulo the unused variables is tested separately for every
choice of the individual basis indices.

\section{Polynomial coordinates with a distinguished physical slot}\label{coordinates}
All ideals and their homogeneous components in this section use a
square-free multidegree on distinct physical slots.  A generator on
a support $I$ is a multilinear form on $I$. For a support $I$, its
strictly lower ideal is generated by the listed forms whose supports
are proper subsets of $I$. The slope at $I$ is at least $L$ if every
nonzero base $t$-space of labels on $I$ contains a form of
strength $>Lt$ relative to that ideal. Strength counts proper
partition products on $I$. At a pair grade this can be measured by
ordinary matrix rank. A bounded change between this convention and
strength on a direct sum of physical spaces follows by taking the
homogeneous component for $I$. If a lower input is stated for a
whole degree rather than separate support grades, a $t$-space has
a projection of dimension at least $t/2^n$ to one grade; projecting
one strength product to that grade costs at most $2^n$ partition
products. Increasing fixed slope thresholds supplies that input as
well. In this section $n$ counts the physical slots. Constants may depend on $p,n$. They are independent of every physical and index dimension.
A preexisting independent unary list is allowed without size charge:
base slopes on nonlinear grades are tested after setting those
unaries to zero. Sublist restrictions to the slots of a grade inherit
the same slope, since a multilinear identity there lifts to the
original product, and restricting unused independent variables to zero
removes generators touching them.

We prove the following step, jointly with the lower tensor
inductions. Fix $n$ physical slots and distinguish slot $j$.
Call a generator scalar if it misses $j$ and marked otherwise.
Scalar generator degrees may range all the way up to $n-1$, regardless
of the maximum degree $h$ of the marked list. Assume the deterministic
relative pencil estimates and the full multilinear charts on fewer
than $n$ slots, and the coordinate and coefficient conclusions below
on fewer slots. The list admits free polynomial coordinates in every
square-free multidegree through the $n$ slots at sufficiently large
fixed slopes. More precisely, if $2\le h\le n-1$ and $H$ denotes all marked
generators of degree $h$, let $S$ be the scalar list and $V$ the
remaining marked list. On an initial physical product of codimension
$c_0$ suppose
\[
             \sum_i H_iP_i\in(S,V)+E,\qquad \operatorname{pr}E=w .
\]
For each support $I$ of $H$ group the coefficients into one tensor
with a high-label slot and its $n-h$ complementary physical slots.
On that initial product let $v$ be the sum of the partition ranks of these tuples modulo the
original scalar ideal on their respective complementary slots,
allowing the high label in arbitrary multipliers. If the strong
slopes of the original grades are $L_A$ then
\[
              v\ll_{p,n} w+c_0\sum_A L_A^{-1}.                 \tag{M}
\]
The implied constant is independent of all grade dimensions and all
slopes above the chosen thresholds. The loss dimensions $z_A$ below and the reciprocal slopes in (M)
range over nonlinear support grades. If $U_i$ is the common kernel
of the original unaries in slot $i$ and $Y_i$ is the initial
restriction, first work on $U_i$ and restrict there to $U_i\cap Y_i$.
The total codimension within the $U_i$ is at most $c_0$. To return a
coefficient tuple to its complementary slots in the $Y_i$, lift
factor by factor using linear sections. Replace any lift of a restricted original scalar generator by the
original generator on the $Y_i$. The resulting discrepancy belongs to
the ideal of the defining unaries of $U_i\cap Y_i$ in $Y_i$.
On a complementary slot every such unary is the restriction of an
original scalar unary or a linear combination of these, so the
discrepancy is free in (M). Tests on proper multidegrees are the
corresponding smaller-slot statements. In
particular positive scalar slopes impose no bound on the number of
scalar variables. A scalar generator can enter the ideal on the
support of a marked generator only in strictly smaller degree,
because it misses $j$.

Induct at this fixed $n$ on $h$. If no marked generator occurs, free
coordinates through the $n$-slot degree follow by tensoring the
corresponding free coordinates on $n-1$ scalar slots with the
ordinary $j$ slot. Here a scalar supported on all $n-1$ remaining
slots is legitimate even when the outer statement was phrased only
for proper generators: in the full square-free degree the coefficients
of full-support generators are constants, and their independence
modulo all proper generators follows from positive slope. Adjoining
them as extra independent leading variables preserves freeness through
this degree. The same observation applies on any smaller physical support
when checking syzygies in its top square-free degree. For $h=1$ take the ordinary basis of independent
marked unaries as extra coordinates of that slot. The same holds
when an arbitrary independent unary space is present in another
slot: first quotient by all such unaries and lift successively in
their unary ideal filtration. Explicitly its associated graded is a
polynomial extension of the restricted ring, so the least unary
order of a nontrivial relation would contradict independence on the
kernel. This works on the square-free downset and never charges
ambient unary dimension.

\subsection{Partition products with one factor in the original ideal}\label{oldside}

Suppose a tensor $X$ of partition rank at most $e$ on $2\le m\le n$
effective slots lies in the ideal of a strongly cleaned list $B$,
each of whose generators is on a nonempty proper subset of these
$m$ slots. If $m=n$ assume
$B$ has marked degrees at most $h-1$. Then $X$ is a sum of $O_{p,n}(e)$
partition terms each having one whole side in the original $B$ ideal
of that side. The proper-support hypothesis matters. If a matrix
$g$ itself were the only generator on two slots, the ideal $(g)$
would be zero on both individual slots even though it contains $g$.
For $e=0$ the assertion is immediate. In a shortest presentation
of $X$ append that side of each rank product \emph{which misses the
distinguished slot}. In any arity $m<n$ arbitrary sides may instead
be used. Thus for $m=n$ every appended label is scalar. Clean jointly
to fixed thresholds sufficient for truncated freeness, using the
outer hypotheses on the support of each failing grade (size $\le n-1$).
A failure for a subspace in grade $A$ generates only strict-subset
labels; a scalar failure generates only scalars, while a marked
failure can generate marked factors only in strictly smaller degree.
Inner induction at $h-1$ supplies the required free coordinates in
arity $n$, and outer induction supplies them at all smaller arities.
Slopes before appending are taken sufficiently high for the loss count
below, here with $e$ added inputs. The local cleaned list therefore
has $O_{p,n}(e)$ new and lost directions, and $O_{p,n}(e)$ additional
unaries. For an original unary list of arbitrary size perform cleanup
on its kernel. Include it among the old coordinates on lifting and
choose a complementary span for additional unaries.

On the final restricted product choose the homogeneous working
representatives with actual surviving old forms first, denoted $O$,
and choose actual lifts for every other generator. On the original
effective product augment the latter list by a basis for the extra
deleted unaries, calling this small list $N$. The joint list $O,N$
has free coordinates in the required degree, by the unary filtration
just explained. Every $g$ among the $O(e)$ exceptionally lost
original directions belongs to $(O)+(N)$ there. Write
$g=g_O+g_N$. Both $g$ and $g_O$ are in the original old ideal, so
$g_N$ is also old. In any original old presentation of $X$, the
terms $g_N$ times their unrestricted multipliers give an acceptable
sum $R_o$ with $O(e)$ terms contained in $(N)$ and $X-R_o\in(O)$.
In the short rank presentation each of the appended sides similarly
lies in $(O)+(N)$; transfer its whole $O$ part times its opposite
side to an acceptable sum $R_s\in(O)$, with $X-R_s\in(N)$.
Thus $X-R_o-R_s\in(O)\cap(N)=(O)(N)$ in the physical degree, by
the truncated coordinates. Group by the $O(e)$ generators of $N$:
each complementary multiplier is in $(O)$ and each resulting term
has a whole old side on its proper support. Homogeneous
representatives suffice throughout.

\subsection{Regularizing a relation with a marked highest degree}\label{prepare}
From a minimizing presentation for $v$ change the tuple modulo $(S)$
and transfer these changes into the original relation. In each
partition term of the tuple append the side not containing the high
label. Because $j$ lies in every high support, this new actual factor
is scalar; its degree may exceed $h$. From each original error
partition append the side missing $j$, again with no degree
restriction. The original sizes are all $\le n-1$.
Clean $S,V,H$ with these $O_n(v+w)$ scalar inputs to sufficiently
high \emph{fixed working} slopes for every smaller test below. The
latter are selected in advance using the outer hypotheses and inner
induction, including the higher working thresholds for the single
old-side presentation. Clean on the initial product, removing further
physical unaries as necessary. Weak direction capture on each grade
uses only the deterministic relative pencil bound of that proper
grade; any required regularization of its lower ideal is charged
to discarded lower-grade dimensions.

Let $z_A$ be the dimension of original directions at grade $A$ lost
modulo all final strict lower forms on the final product, including
dependencies, and put $z=\sum_A z_A$. Choose actual original
representatives first in each surviving grade so this is the
appropriate lost dimension. In descending physical degree the
number of additions, removals and extra unary deletions is
$O_{p,n}(w+v+z)$: losses other than original dimensions charge to
an ordinary input or to a previously added generator in a
strictly higher physical degree. This is true also for a scalar
grade of degree above $h$; its lower additions are all scalar.
Every element of the original $z_A$ space has original relative
strength $O_{p,n}(c_0+w+v+z)$ by lifting the lower-ideal expression,
paying once for each nonold lower direction and each physical
restriction. For pair grade the numerical matrix bound is twice
the codimension. Large original slopes give
\[
 z\ll_{p,n}(c_0+w+v)\sum_A L_A^{-1}
\]
by absorption. This dimension bookkeeping permits arbitrarily many
unchanged old scalar and marked directions.

Return only to the initial product of codimension $c_0$ and include
all the \emph{further} removed unaries among the working generators.
Any further independent unary can be included as a working
coordinate by the least-unary-degree argument above. Polynomial coordinate
statements then hold on the initial product even if some unreduced forms
have additional terms containing these unaries. Let $B$ be every working generator except the surviving marked
degree-$h$ forms $H'$, chosen as actual original combinations. The
remaining marked generators of $B$ have degrees at most $h-1$:
all ordinary appended inputs were scalar, and cleanup only creates
strict-subset supports. Thus $B$ has free coordinates through the
$n$-slot degree by inner induction and the unary lifting argument.
Its scalar subgroup $O_s$ of actual surviving original scalar
representatives will be free for the final coefficient estimate.
For the relation computation quotient by all marked variables of
$B$ and by $O_s$. This leaves free coordinates on the remaining
scalar variables of $B$ in the same square-free downset. Every
coefficient $P_i$ misses $j$, so a term with a marked factor can
never be needed on its own complementary grade.

After original basis changes there is, modulo that quotient ideal,
an identity
\[
              \sum_i H'_i P_i = \sum_{a\ll z+w} \gamma_a A_a,
                  \qquad \gamma_a,P_i\in(B).               \tag{1}
\]
The right consists of lost original scalar and marked directions
times their unrestricted actual multipliers, lost original high rows
times their coefficients, and one selected scalar side of each
of the $w$ original errors. Each belongs on the initial product to
the required working ideal by lifting from the final restriction.
Good original marked directions from $V$ are quotiented out
literally, and good original scalars belong to $O_s$. Restoring the
lost high rows at the end costs $z$ index slices. The coefficients
of the surviving true old high combinations were changed by only a
base-linear, grade-preserving basis change in their index.

\subsection{Recovering coefficients in the original scalar ideal}\label{coeffstep}
Display one working $B$ factor from $P_i$ on the left of (1) and
only from $\gamma_a$ on the right. Terms with a displayed quotiented
variable vanish; on the target side they were genuinely old scalar
factors. Let $q=z+w$. At each working order group by the unordered
collection $Q$ of disjoint displayed scalar support grades, replacing
each basis list on one such grade by a virtual label slot. The right
coefficient $S_Q$ is a tensor on the virtual slots and unused raw
slots of ordinary partition rank $O_{p,n}(q)$. At the first order
each original term retains its untouched side $A_a$, and its other
side contains the new label. The induction below preserves this
rank bound; only boundedly many support patterns and orders occur.

Here is the precise coefficient comparison. For each surviving support
$I$ let $L_I^{\rm lab}$ be the formal vector space on the working
generators of that support which survive the quotient, and $\mathcal J$ the ideal of the surviving variables
in the quotient. In the square-free multidegree $[n]$, the
$\ell$th associated graded piece for $\mathcal J$ is
\[
 \bigoplus_{\substack{Q\text{ disjoint surviving supports}\\ |Q|=\ell}}
   \left(\bigotimes_{I\in Q}L_I^{\rm lab}\right)
        \otimes (R/(B))_{[n]\setminus\bigcup_{I\in Q}I}.
\]
Indeed the coordinate expansion from the inner induction is unique.
Modulo $\mathcal J^{\ell+1}$, terms of order $\ell$ retain exactly the
coefficients with no surviving factor. The variables already killed also
vanish, leaving $R/(B)$ on the unused variables. Distinct choices of
labels in a slot of $Q$ are linearly independent. Thus an equality in
the $Q$ summand means actual membership of every coefficient difference
in the unused ideal, including when those differences are assembled
into a tensor on the label slots. Applying this description to (1) gives
\[
          S_Q-\sum_i H'_i p_{i,Q}\in(B_{\rm unused}),       \tag{2}
\]
coordinatewise and hence as a homogeneous polynomial tensor with
the external virtual slots. This is the full working ideal on the
unused raw slots, including the variables quotiented earlier.
Only $H'$ whose supports miss all $Q$ occur, and $j$ is still an
unused raw slot. If none occurs set the target part to zero and
go directly to the bounded old-side presentation. Otherwise there
are at most $n-h$ virtual slots and strictly fewer than $n$ unused
raw slots. In a short decomposition of $S_Q$ designate every cut
factor living wholly on the virtual slots. Apply the lower-arity
full chart to these partial scalar equations. If there is only one
virtual slot, these are at most $O_{p,n}(q)$ linear equations.
Use a projection onto their common kernel as in Section~\ref{start}.
Its difference from the identity has rank at most the number of
equations, including when the other arguments are grouped as one output.
At fixed virtual
inputs the resulting raw $S_Q$ has partition rank $O_{p,n}(q)$:
pure-virtual sides vanish by exact partial contractions and all
other terms retain two nonempty raw sides on each of the boundedly
many pure inputs in the expansion. The multilinear substitution
preserves (2), because its raw generators do not depend on virtual
arguments. For $q=0$ use the identity without chart cost.

If more than $h$ raw slots remain, use the smaller-total-order
version of (M) on these raw slots, with distinguished slot $j$.
After quotienting the working raw unaries their slopes hold on the
remaining sublist; freeness on a proper physical sublist and its
relative strength follow by killing all other slots. The bound applies
with $w=O_{p,n}(q),c_0=0$ in the reduced test. Lift working unaries
on the complementary coefficient slots as free $B$ terms. This gives
at every virtual evaluation a relative rank $O_{p,n}(q)$ on each
target high-index tuple modulo its leftover scalar $B$ ideal.
If \emph{exactly} $h$ raw slots remain, keep one virtual slot live,
with the other virtuals fixed. Every value yields a combination
of $H'$ of strength $O_{p,n}(q)$ relative to the working lowers on
its support, since it differs from the evaluated error by (2).
These values form a linear image, so its dimension is $O_{p,n}(q)$
by the working slope. This is ordinary matrix rank on high index and
the kept virtual slot. The case never invokes a rank on just a single
index.

If $q=0$, the entire residual coefficient is already in the raw
ideal: test all tuples of basis vectors in the virtual slots and use
linearity of the ideal; in the empty-raw-complement case the initial
matrix vanishes. Thus zero budgets introduce no additive constant
in reinsertion. For positive $q$, restore the uncontracted expression
one virtual variable at a time.
For fixed outer virtual inputs use the lower deterministic relative
pencil theorem on the current effective coefficient tensor (high
index, unused coefficient variables, and virtuals already restored).
Each pencil being tested has arity at most $n-h<n$.
Its old ideal consists of scalar $B$ factors on the leftover raw
coefficient slots. The theorem bounds the fixed additions by
$O_{p,n}(q)$ relative to that working list: if it newly regularizes
old directions the same descending loss count applies, since all
its original scalar slopes were chosen as high as required for the
fixed lower-dimensional call. Impose original working unaries for
free. To see the bound after reinstating the variable $u$, let $\mathcal D$
be the newly chosen fixed factors in the current pencil and let
$\mathcal B$ be its original coefficient ideal. Its image lies in
$(\mathcal B,\mathcal D)$. The homogeneous multiplication map from
the direct sum of complementary coefficient spaces onto this ideal
component has a linear section. Composing it with the linear pencil
in $u$ gives
\[
 p(u,t)=\sum_{D\in\mathcal D}D(t_{I_D})M_D(u,t_{I_D^c})
             \pmod{(\mathcal B)}.
\]
Each new summand is one partition product with $u$ on the multiplier
side. Thus the tensor with $u$ restored has relative partition rank
at most $|\mathcal D|=O_{p,n}(q)$.
The restored argument can now be internal in the next call. Finally
undo the original chart at cost $O_{p,n}(q)$, using all nonvirtual
coefficient slots jointly as the extra output and splitting them
back into their separate slots afterward. Thus for each target grade
there is an actual $p_{i,Q}^{\sharp}$ of effective rank $O_{p,n}(q)$,
with $p_{i,Q}-p_{i,Q}^{\sharp}$ in its unused scalar $B$ ideal.

Subtract this part from the targets and subtract the same
$\sum_i H'_i p_{i,Q}^{\sharp}$ from $S_Q$. In a partition
presentation substitution of the whole physical $H'$ tuple for the
high index preserves the cut. Thus the new right coefficient is in
its leftover working ideal by (2), and has actual effective rank
$O_{p,n}(q)$. The effective arity is at most $n$; even if equality
holds (all displayed grades are unary), the distinguished original
slot $j$ is available and all raw marked working factors in the
leftover ideal have degree $<h$. Apply the single old-side
presentation above with this distinguished slot, extending the old
raw system to the effective slots. At least one displayed label slot is
present. Every leftover generator uses only raw slots, so even a
generator occupying all remaining raw slots is properly supported
in this application. Its support grade and strict lower ideal there
are unchanged by adding the independent virtual slots. Expand just the
whole working-ideal side of each product by one more unused factor.
The opposite side is untouched and the expanded side retains its
new label, so the next effective right coefficients again have
partition rank $O_{p,n}(q)$. If the displayed factor is quotiented,
that term vanishes in (1). This also covers the case that the displayed variable contains $j$ and no further high comparison is made in this block. Expand the residual target coefficients
in the leftover scalar ideal without any rank bound, retaining each
true old scalar $O_s$ factor for reconstruction. These are formal
expansions of the exact residual relation, so the induction on
working order continues. In a block with no unused factors the
residual membership means zero. At most $n$ rounds are possible.

Reconstruct by substituting each physical generator for its virtual
label, preserving the proper cuts of the effective coefficient tuple.
Including all extracted $p^{\sharp}$ terms and the lost high rows
gives $v\ll_{p,n}w+z$. Absorbing the occurrence of $v$ in the
lost-direction estimate proves (M). More explicitly, put
$\sigma=\sum_A L_A^{-1}$. Before absorption the inequalities have
the form
\[
 z\le a\sigma(c_0+v+w+z),\qquad v\le b(w+z),
\]
with $a,b$ depending only on the chosen working thresholds and $p,n$.
Choose the original slopes so that $a(1+b)\sigma\le1/2$. Then
$z\le 2a\sigma(c_0+(1+b)w)$ and substitution gives
$v=O_{p,n}(w+\sigma c_0)$. In particular the zero-error conclusion
has no additive constant. When $w=c_0=0$, each top marked
coefficient lies in the original scalar ideal. Transfer each such
coefficient to scalar rows by Koszul syzygies, eliminating every
marked degree-$h$ row. The remaining syzygy uses only the original
scalar variables and marked degrees $<h$, whose square-free first
syzygies are Koszul by the inner induction. Thus every first syzygy
in the $n$-slot degree is generated by Koszul ones. In proper
multidegrees the outer induction already gives this. The multigraded
Koszul/Tor argument (least degree in the downset in the kernel of
the free-module presentation) gives coordinate freeness through this
square-free downset for the full list. This finishes the inner
induction. It includes a pair of complementary equal-degree high
generators: exactly one is marked and its other generator is an
admissible genuine scalar factor of a coefficient. After their Koszul
transfer, scalar-row syzygies with arbitrary coefficients containing
$j$ are governed by the preceding inner stage.

\paragraph{Bounded presentations after the induction.}\label{fulloldside}
The single old-side presentation now holds for an arbitrary strong
proper list on all $n$ slots: in its proof the enlarged list has free
coordinates by the just completed inner induction, also if a marked
degree is $n-1$. There is no capture call on all $n$ slots in proving
this presentation. The order of threshold choices in (M) is the
following. First fix the thresholds for freeness at $(n,h-1)$ and
for the smaller-slot tests. Cleanup to these thresholds has an
addition constant $K=K(p,n)$ for each grade. For the old-side
presentation choose the entering slopes so that
$2^n K(e+z)/L_*$ bounds $z$ with coefficient of $z$ less than
$1/2$. Choose the working slopes in (1) above these entering slopes
and all smaller-arity requirements, including the strong starting
slopes for relative pencil capture. Only then choose the original
slopes in (M), which control losses when cleaning to these working
slopes. All are finite choices on a strictly decreasing induction.
\subsection{Quartic generators with cubic coefficients}\label{quarticcubic}
In seven slots let $D,C,H$ be strongly sloped systems of quadrics,
cubics and quartics, respectively. Given
$\sum H_iP_i\in(D,C)+E$ on codimension $c_0$, with arbitrary
cubic $P_i$ and $\operatorname{pr}E=w$, fix a quartic grade $I$
and choose $j\in I$. Put all quartics missing $j$ in $S$; their
terms on the left can be moved to $(S)$. The marked estimate now
controls the full tuple on $I$ modulo the scalar forms on $I^c$.
This complementary set has three slots, so none of the scalar quartics
can enter that coefficient ideal. It consists exactly of the original
quadrics and cubics supported there. Summing the estimates over grades
gives $O_p(w+c_0\sum L_A^{-1})$, and at $w=c_0=0$ gives
$P_i\in(D,C)$ individually.

At eight slots two complementary quartics can genuinely give a Koszul
relation. A cut $I\mid I^c$ has precisely one marked side. In the
coefficient estimate for that side the scalar quartic on its complement
is allowed. Removing the marked row transfers its entire contribution
to the scalar row by the actual two-generator Koszul relation.
The first-syzygy test on the earlier marked degree then applies to
the resulting scalar-row coefficients, which may themselves use $j$.
This last invocation is needed to control relations among products of
two quartics. The same argument handles equal size complementary
factors at every even arity.

To see why the grouping by label slots matters, a lost quadric can
have the form $(\sum_{a=1}^m u_av_a)$ after restriction, with arbitrary
complementary factor $A$. Its coefficients $v_a A$ can range over an
$m$-dimensional space even when exactly one quadric was lost. In the
proof of (M) their grouped tensor is
$(\sum_a \xi_a v_a)A$, a single product with the virtual variable
$\xi$ on the first side. On promoting a further factor, only the
side belonging to the unused ideal is expanded. The other side stays
intact at each stage. Thus the bound counts one lost direction
independently of $m$. The same check applies to any properly supported
lost factor with one unrestricted partner.

\section{Common factors for arbitrary-order tensor pencils}\label{pack}
Fix $d$, and work only in square-free physical grades, including every
subgrade. Suppose that homogeneous fixed generator systems of every
degree $2,\ldots,d-1$, at sufficiently high fixed successive base
slopes relative to the smaller degrees, have free-module monomial
coordinates through the needed multidegrees on $d$ slots. Assume
the lower-order relative deterministic and random tensor estimates
and the resulting proper charts of the lower orders. Then deterministic
and random $d$-slot tensor capture hold, including relative halving and the count of old directions discarded under regularization.
Write
$W_I$ for the multilinear tensor covector space on $I$.
A packing $P$ is a collection of pairwise disjoint nonempty subsets of
$[d]$. A term supported on $P$ lies in
\[
 \left(\bigotimes_{I\in P}U^I\right)\otimes
 \left(\bigotimes_{j\notin\cup P} X_j^*\right),\qquad U^I\le W_I .
\]
The spaces $U^I$ may depend on the parameter $h$. Their dimensions
are bounded in the construction. Replacing each $U^I$ by a formal
label space for a basis of its factors gives one tensor slot for every
$I\in P$ and one ordinary slot for each unused physical variable.
Substitution of the basis forms reconstructs the original term.
In what follows the native space of an occupied block $I$ means $W_I$,
and its native support means the mode support inside $W_I$, equivalently
the image of the complementary flattening. A strict subblock is a
nonempty proper subset of $I$. Put $\Phi(P)=\sum_{I\in P}(d+1)^{d-|I|}$. There are finitely
many types at fixed $d$. In particular, moving to a proper nonempty
subblock of one occupied block or adding a disjoint occupied block
strictly raises $\Phi$.

\subsection{Regularization and competing partitions}
A triangle in the pencil is the triple of parameter values $h,a,h+a$.
The pencil itself is additive. A chosen representative of each of these
three tensors modulo the fixed ideal may have an additive defect in
that ideal. Factors chosen once for the pencil are called fixed.
Other factors may depend on a single parameter or on a particular
triangle. Such factors will be used in intermediate decompositions
and counted separately from the fixed generators.
\paragraph{Regularization costs.}
Any unaries in the fixed ideal are imposed on the physical spaces
before a stage. At its end their lifts are free fixed-ideal terms.
Start with old homogeneous generators at arbitrarily high original
slopes $L_i$. Suppose $O(R)$ extra generators are appended, a product
of codimension $c_0=O(R)$ is taken, and a fixed set of error products
has size $w$ (normally $w\le R$). Choose actual old representatives
first, separately in every grade, for each surviving old space
modulo the strictly lower working variables. Weak-plane cleanup of
a $j$-dimensional space of degree $q$ uses relative $q$-pencil
capture on physical grades and $O_{p,d}(j)$ ordinary additions
at strictly smaller degrees at fixed working thresholds. Lower
old cleanup within such a call is charged in the corresponding
lower degrees. Linear dependence after restriction counts as a
lost direction. If $z_i$ original directions at degree $i$
have become expressible in strictly lower working variables, write
$z=\sum z_i$. Each nonold direction discarded charges to an input at
its own degree, or a lower-grade addition from a higher discarded
direction. Because degrees strictly decrease, all additions and
further true restrictions cost $O_{p,d}(R+w+z)$ in total. Lifting
the expressions of the original lost subspace costs one product
per new lower generator and one per removed unary, uniformly for
each member. Its original strength is $O_{p,d}(c_0+R+w+z)$
modulo original lower generators. For pair grades use the numerical
rank bound of twice the codimension. Taking the original slopes
large and absorbing gives
\[
          z=O_{p,d}((c_0+R+w)/L_*),\qquad L_*=\min L_i.
\]
The same accounting applies when a bounded number of extra partners
is appended each time a previously unmarked old direction dies.
Keep the marked directions in a separate subset of the original
basis: their lower ideal memberships persist under enlargement of
the effective ideals. Mark one complement for every newly lost
old direction and split its terms off the old presentation. Thus
the cost of the extra partner inputs is $O_d(z)$ over the entire
test, even when repeated cleanups alter the complements. The process
terminates on finite-dimensional spaces. All constants may depend on
the fixed weak thresholds, chosen sufficiently high in advance for
the finitely many strictly lower effective-slot tests; they do not
depend on the large original slopes.

\paragraph{The lower-order crossing lemma used at initialization.}
If $T$ has flattening rank $\le u$ on $I|J$, $|I|,|J|\ge2$,
and is a sum of at most $u$ products on other cuts, it belongs to
the ideal of $O_{p,d}(u)$ factors on proper nonempty subsets of $I$
or of $J$. The inputs are $\mathrm{Ran}_{|I|}$, $\mathrm{Det}_{|I|}$,
$\mathrm{Det}_{|J|}$ and the proper base-field jet chart for subsets
of $J$. If $u=0$ the conclusion holds immediately. Group the products
whose cut does not split $I$. Each has a factor on a proper nonempty
subset of $J$; put those factors into $D_0$ and remove the grouped
terms to get $T_0$. Every remaining term splits $I$. At every pure
$J$ input, $T_0$ as an $I$ form has partition rank $\le u$.

Use one full jet chart on $J$ killing $D_0$. Once its data are fixed
it is $\psi(y)=[t_J]\bigotimes_{j\in J}(a_j+t_j y_j+c_j(t))$
where square-free jet variables are used, each nonconstant
$[t_S]c_j$ has values in a fixed space $N_j$ of dimension $O(u)$
and is multilinear in its raw inputs in $S$; constant terms may be
absorbed into $a_j$. Its value is a bounded sum of pure tensors.
Write $E$ for the flattening image on $I$, of dimension $\le u$,
and $\bar T=T\circ\psi=T_0\circ\psi$. At every pure $J$ input,
$\bar T$ lies in $E$ and has $I$-partition rank $O_d(u)$. Fix
one raw $j\in J$. Varying that input, with all other $J$ arguments
uniform and fixed, gives a random subspace of $E$. Apply
$\mathrm{Ran}_{|I|}$ to capture it by $O(u)$ proper $I$-factors $D_I$
on probability $p^{-O(u)}$. Modulo $E\cap(D_I)$, $\bar T$ vanishes
for every $y_j$ on that event. Thus every scalar contraction of the
quotient $J$-tensor has bias $\ge p^{-O(u)}$, by averaging $y_j$.
The linear analytic-rank comparison gives partition rank $O(u)$,
and $\mathrm{Det}_{|J|}$ captures the resulting scalar pencil with
$O(u)$ proper $J$ factors. Using any vector-space section to lift
from $E/(E\cap(D_I))$ shows that $\bar T$ is in the joint ideal.
For $T_0-\bar T$ expand the jet: every term has a nonconstant
correction $[t_S]c_j$. If $S\subsetneq J$ its $O(u)$ coordinates
in $N_j$ are allowed proper $J$ factors. If $S=J$, all other
$J$ inputs in this term are fixed constants; the linear pencil
of $I$-forms obtained as $[t_J]c_j$ ranges in $N_j$ has maximum
rank $u$ by the pure-input property of $T_0$. Its $O(u)$ proper
$I$ factors follow from $\mathrm{Det}_{|I|}$. The removed products
with factors in $D_0$ also qualify.

\paragraph{Initializing the fixed ideal.}
For the relative assertion with an arbitrary starting list, normalize
that list before the first halving. Use the fixed upper thresholds
chosen in the parameter argument below. On a proper support $I$,
a failing $t$-dimensional plane has maximum relative rank at most
$L_I t$. Apply relative capture on $|I|<d$ slots with its current
strict lower ideal, adjoin the resulting lower factors, and discard
the $t$ directions now expressible in those lower factors. Impose
new fixed unaries on their kernels, retaining the unaries in the
ideal on the original spaces. On that product the enlarged ideal
contains the preceding ideal, so every relative rank can only
decrease. Termination follows by ordering the numbers of live
nonlinear directions lexicographically from highest degree to lowest:
a capture removes directions at its own degree and adds directions
only in smaller degrees. Include these initial losses in the same
degree-by-degree count as the later normalizations
(Section~\ref{scaleiteration}). This first pass depends only on the
starting list. If the list already meets the upper thresholds, it
requires no additions. In particular, for the strong-starting-list
bound the entering slopes may be chosen above these thresholds, and
for the absolute theorem the starting list is empty.

\paragraph{The bounded-plane argument with strict-subblock deletions.}
Let $\mathfrak a$ be the old ideal, and let $R_h$ be canonical
minimum representatives modulo it, with $\operatorname{pr}R_h\le v$.
For a balanced cut let $F_h$ be the component on just that cut.
In a triangle the old element $G=R_h+R_a-R_{h+a}$ has ordinary
partition rank $\le3v$. The current ideal is generated on proper supports and was normalized
before this step. The \hyperref[fulloldside]{full-arity presentation} at the end of
Section~\ref{coeffstep} therefore gives a presentation of length
$O(v)$ with one factor of each term in the old ideal. Its terms on $I|J$ give an aggregate $G_0$
of native rank $O(v)$ in $\mathfrak a_I\otimes W_J+W_I\otimes
\mathfrak a_J$. Subtracting all other terms from the short
representations gives both native flattening rank $O(v)$ and an
$O(v)$-term representation on competing cuts for $\delta F-G_0$.
Apply the preceding crossing lemma. In the two side spaces initially
quotiented by $\mathfrak a_I,\mathfrak a_J$, each triangle of $F$
therefore becomes exact after deleting the degree-side ideal of
at most $C v$ strict-subblock factors.

For fixed native additions $D=(D_I,D_J)$ let $R_u(D)$ be the
maximum over input labels of the minimum native rank modulo $D$
and such strict-subblock deletions of total length $\le u$.
Start with zero additions. Take $u'=p^2u+C p^4 v$, and choose an
anchor $a$ attaining $R_{u'}(D)$. For each $h$ make one common
refinement of the minimizing lists for $u$ at all $\le p^2$
points of the plane $\langle a,h\rangle$ and of all triangle lists
there. Its total length is $\le u'$ and in the resulting two
quotient spaces the table on the plane is exactly linear, of maximum
numerical rank $\le R_u(D)$. Its generic rank is
$\le pR_u(D)/(p-1)$: the multiplicity of a nonzero generic
$s$-minor at any specialization of rank $r$ is at least $s-r$,
while its average multiplicity is at most $s/p$. The anchor still
has rank at least $R_{u'}(D)$. Quotienting by its full row and
column spaces lowers generic rank by at least this amount:
a residual minor augments the anchor minor in the generic pencil
shifted by a scalar multiple of the anchor, by its leading scalar
coefficient. Adjoin the two original native support spaces of $F_a$
to $D$; together their dimensions are at most $2v$. Their images
contain the tested row and column spaces for every refining list.
Consequently the new robust rank at $u'$ is at most
$pR_u(D)/(p-1)-R_{u'}(D)$. If $R_{u'}(D)$ was already at most
$pR_u(D)/(2(p-1))$, increase $u$ without new fixed factors.
Thus each round gains the factor $p/(2(p-1))<1$. After a bounded
number of rounds one has $\epsilon v$ residual, $O_{p,d,\epsilon}(v)$
total native additions, and $O_{p,d,\epsilon}(v)$ moving deletions
per label. Each nontrivial addition is decoded from the single
anchor label and the fixed canonical representatives; whether the
addition is made is a single discrete choice. Combining the boundedly many cuts is
done after proving the estimates for each on the same initial
representatives. No scalar Gowers inverse theorem enters here.

\emph{Initial balanced cuts.}
The strengthened bounded single-element old-ideal presentation,
proved by the two presentations and the intersection $(O)\cap(S)=(O)(S)$
after adjoining deleted unaries as variables, supplies the exact
native old ideal on either side of every specified balanced cut of
a short old-ideal element. The crossing-cut fragmentation lemma
and bounded-plane compression apply to each $I|J$ with $|I|,|J|\ge2$:
both sides have at most $d-2$ slots, and every chart on $J$ tests
strict subblocks of $J$. For canonical length-$v$ representatives
modulo the old ideal this yields $O_{p,d,\epsilon}(v)$ fixed
generators, ordinary residual error $\epsilon v$, and moving
strict-subblock deletions of the same bounded size on the individual
sides. The ranks in these compressions are native flattening ranks.
Indeed in lifting a residual modulo native ideals $A,B$ on the two
sides, lift its small matrix inside the two original supports $L,H$.
The remaining tensor belongs to
$(L\cap A)\otimes H+L\otimes(H\cap B)$; splitting either ideal
by a linear section retains the whole opposite support. The
resulting nonunary packings therefore have two genuine occupied
blocks, one a strict subblock of its cut side, and all of their
native support dimensions are $O_{p,d,\epsilon}(v)$. Send any
term with a bounded singleton factor to its ordinary unary pool.
The initial singleton cuts are covered by that pool as well. When
there are no balanced cuts this is already the initial presentation,
with zero rank error.

\subsection{Partition rank after grouping coefficient indices}\label{packcoeff}
The word \emph{token} below means a single displayed generator with
its formal label index still variable. Its original physical support
has been replaced by this one label slot.
Work on a product with a truncated free-module coordinate list $B$,
graded by physical supports of size at least two. Quotient by the
variables whose support is free for the target test. Suppose an
identity has left side of working-variable order at least $m\ge2$
and right side a sum of $w$ physical partition products such that
both factors of each product are in the working ideal. Discard terms
already zero in the free quotient. Assume the preceding bounded
single-element presentation in strictly fewer physical slots whenever
applied to the sublist of working forms on the remaining raw slots.
Choose the working thresholds sufficiently high for these smaller
applications in advance. Extending the raw ring by any virtual label
modes does not lower strength of a leftover-only polynomial: restrict
the virtual variables to zero. Restriction to a sublist of physical
grades can only increase relative strength. For multigraded forms on
the leftover grades use the corresponding ordinary homogeneous
statement or its equivalent up to the bounded multigrading loss.

Expand each right factor as one listed working generator times an
arbitrary remaining coefficient, summing over grade and basis label.
Group products by the unordered grades $Q=\{I,J\}$ displayed from the
two sides. The coefficient $H_Q$ is an actual tensor on effective
slots: a separate label slot for each displayed grade and one ordinary
slot for each unused physical variable. It has partition rank
$O_d(w)$, since each original product contributes a bounded number of
products across its original cut, now with the original sides' new
labels in the respective sides. No quotient-coordinate section is
applied to the uncontracted leftover argument.

Inductively suppose the right side is expressed by terms with
$\ell$ displayed tokens, with the sum of the effective partition ranks
of the grouped $H_Q$ at most $C_{d,\ell}w$. If $\ell<m$, the
order-$\ell$ part of the relation vanishes. Independence of the
monomial blocks over $R/(B)$ says each $H_Q$ belongs as an actual
effective tensor to the ideal generated by all working generators
whose supports are among the unused raw slots. Here every coordinate
in the displayed labels is independently in that leftover ideal, so
there is membership in the polynomial ideal even with the labels
present as genuine separate variables. There are strictly fewer than
$d$ effective slots, since a displayed token replaced a block of at
least two variables. Apply the ideal presentation of Section~\ref{oldside} on
these effective slots. For each resulting product expand just its
old-ideal side as a sum over the unused-slot generators occurring on
that side. For a given newly displayed grade $K$, group all labels of
that grade. After replacing its raw variables by the new label on
the same side this is still one partition product, since the other
side was untouched and is nonempty, and the first still has the new
label. Free new variables vanish in the original coordinate quotient.
Regrouping over the finitely many $(Q,K)$ gives the induction with
$C_{d,\ell+1}w$. This procedure produces actual multilinear coefficient
tensors, not multiplicative sections on the leftover quotient.

At order $m$ the actual $H_P$ on any specified target block $P$ has
partition rank $O_d(w)$. It is a lift of its associated-graded class
modulo the leftover ideal. When comparing to a main packing from
restricted original generators, take independent projections in each
native label mode followed by independent sections to original
labels; the effective partition bound survives.

\paragraph{Isolating any nonunary packing.}
At a stage let $R$ bound the sum of dimensions of the moving occupied
supports and the number of unary slices in a triangle. Let $w$ be
its partition-rank error. Work on the product killing the supplied
unary slices and unary sides of the error; these are moving true
deletions of cost $O(R+w)$. Append all active factors and both sides
of every other error product. On this product the relation between
the active packings includes a member of the old ideal. Use one
arbitrary old expansion, grouped by its old grade and basis label
with a single complementary partner per label. When an original
direction becomes expressible in lower working factors, apply a
constant basis change to the current unmarked old generator space,
with the contragredient change on the arbitrary partner list. Split
off that direction times its actual transformed partner as one
exceptional product, and append the partner to the working system.
If the partner is unary impose its kernel. Repeat the preceding
cleanup until the remaining formal old directions have independent
leading symbols with lift equal to the actual old forms. Mod out by
these literal surviving old variables. The right side of the relation
there has $O_{p,d}(w+R/L_*)$ actual partition products both of whose
sides are in the working ideal. An exceptional old factor belongs
to working lower factors, while its own partner was appended.
There is no estimate involving the dimension of the initial old
list, and no expansion cost per coefficient monomial. If $w>R$
the component of interest, having a native mode of dimension $R$,
can instead be charged entirely to the rank error of that triangle.

Take a target packing $P$ of smallest remaining $\Phi$ and also
quotient by all working variables whose grade does not belong
to $P$. A surviving term from a competitor $P'$ must show at
least one target variable within each of its occupied blocks:
each supported factor is a working generator leading symbol plus a
polynomial in strictly smaller variables, without constant
coefficient in the full working ideal. Thus there is an injection
from the blocks of $P'$ to distinct blocks of $P$, with the latter
contained in the former. It follows that $\Phi(P)\ge\Phi(P')$,
strict unless the packings agree. Minimality leaves only the target.
Each of its native factors can only contribute its own leading
coordinate. Its order is exactly $m=|P|$ or the term vanishes.
Associated grades in the quotient are valid because the removed
variables are a sublist of the free monomial coordinates. Apply
the coefficient argument of Section~\ref{packcoeff}: after displaying one surviving variable
from each error-product side the grouped coefficients have effective
partition rank $O_{p,d}(w+R/L_*)$. For every order
$\ell<m$ their classes modulo all working variables on the unused
raw slots vanish. They therefore belong to the actual leftover
ideal, by testing coefficientwise on independently variable label
modes. The strengthened bounded old-side presentation on this
effective tensor involves fewer than $d$ physical modes, since
each displayed block had size at least two. The old generators
used on it are the entire working list restricted to raw unused
slots; extending them to independent virtual label slots preserves
their strengths, by setting the extra variables to zero. Expand
only the whole old-ideal side of each new product and group by its
new grade, keeping the opposite side intact. Each effective partition
cut is preserved. Iterating reaches order $m$ at bounded-factor
cost. This gives the tested leading coefficient a lift of rank
$O_{p,d}(w+R/L_*)$, up to the full raw working ideal on unused
slots. All virtual label projections and sections are taken in
separate occupied modes, preserving these partitions. No arbitrary
section on a product of leftover arguments is applied to a small
error. To identify the native quotient, fix $I\in P$ and put
$U=U_h^I+U_a^I+U_{h+a}^I$. Each of its vectors was appended in the
triangle test. Map $U$ to the working degree-$I$ label space
modulo the actual surviving old directions there, by restriction
and passage to the quotient by the strict lower working ideal.
Write $\pi_I$ for the resulting map. On $U$ its kernel is exactly
\[
 U\cap\bigl(\mathfrak a_I+(N_{<I})_I\bigr).
\]
Here $N_{<I}$ consists of the nonold working factors strictly inside
$I$ and the unaries inside $I$ defining the test product, lifted
homogeneously before restriction. Indeed a zero symbol is a sum
of literal old representatives on $I$ and strict lower working
factors on the test product. On lifting, every discrepancy lies
in those defining unaries. Conversely every factor in the displayed
ideal either is old, has strict lower working grade, or vanishes
on the test product. Lost old directions of grade $I$ already lie
in strict lower working factors there. The number of listed generators in
$N_{<I}$ is $O_{p,d}(R)$, and every one is on a strict subblock
because $|I|\ge2$. Project the effective coefficient separately onto
each $\pi_I(U)$ and identify it with the image of $U$ in this native
quotient. No section on the space of all unused arguments is needed.
The leftover nonold factors likewise number $O_{p,d}(R)$.

\paragraph{Restriction to prescribed unary supports.}
Suppose $A$ has unary support dimension $\le R$ on each member of a
nonempty subset $S$, equals outside unary nuisance of size $b$ plus
an error of partition rank $e$ plus an old-ideal element. Start
with that old expansion grouped by support grades as one-factor
packings in nonfree old variables (their supports meet $S$), and
the separate free ideal made of old generators disjoint from $S$.
Process smallest remaining $\Phi$. Previous promotions take a
current packing to one with at least one extra nonfree old factor.
The target has some occupied $I$ intersecting $S$. In this test
kill $A$ in $s\in I\cap S$, all outside unary nuisance and all
unary factors of the error terms. Append both sides of every residual
error product. Clean to the weak working thresholds; no moving
active supports are appended in this test. On setting $M=R+b+e$,
the numbers of additional working labels and further unary deletions
and the kernel dimension of the original-to-leading-label map at
each grade are all $O_{p,d}(e+M/L_*)$ by the same old-loss
accounting with initial restriction cost $O(M)$, input width $O(e)$.
These statements hold even if the formal original-old labels of a
target packing have unbounded total dimension. A genuinely free
old generator can have lower terms only on its own raw subgrades,
all disjoint from $S$. Kill all free working variables and variables
of non-target grade, retaining all same-grade leading coordinate
directions at nonfree occupied grades. Thus the original free ideal
is zero in this test; no charge for an arbitrary free partner.
Competitors cannot contribute by the same injection/minimality
argument. With $m=1$ the right side has order at least two and
supplies no error coefficient. With $m\ge2$ the coefficient argument of Section~\ref{packcoeff} again gives an actual small effective-partition lift. Returning
the target's original native abstract labels loses one ordinary
physical partition product per missing leading direction. The raw
leftover coefficient now lies in the working ideal there. Each of its
$O_{p,d}(e+M/L_*)$ nonold leftover generators costs one physical
partition product for the full original labelled tensor. A genuine
original leftover generator either belongs to the free ideal or
adds one old factor to the target packing. Restoring restrictions
on unused slots costs outside unaries for the original large outside
deletions and rank error for the remaining small ones. The large
deletion of $A$ at $s$ lies inside an occupied block and requires
no raw-slot restoration, since one substitutes original forms for
their abstract labels. Repeating the bounded number of tests gives
the claimed restriction estimate with $O_{p,d}(R+b)$ outside slices and small error
$O_{p,d}(e+(R+b)/L_*)$, relative to the original free ideal.
This argument uses the same coefficient comparison in every generator degree.

\subsection{Removing a moving support by one translation}
Here are the remaining one-shift estimates, including the treatment
of unused physical variables. Throughout a stage, use the same fixed
ideal and the same canonical table on the pre-training physical
product. For each label $h$ in the pencil write $A_h$ for its
component of the target type, and $r_h$ for its previous ordinary
partition error. The uniform support cap, with all constant factors
for the finitely many types included, is $R$, and
$e=\mathbb E_h r_h$. A target with $m\ge2$ occupied nonunary blocks
has the form
\[
 A_h\in\bigotimes_{I\in P}U_h^I\ \otimes              \bigotimes_{j\notin\bigcup P}W_{\{j\}},
 \qquad U_h^I\subset W_I,\quad \dim U_h^I\le R .
\]
The preceding isolation certificate for the signed triangle of this
component uses $w=r_h+r_a+r_{h+a}$. It quotients each occupied
mode by its fixed native ideal and moving strict-subblock ideals
of budget $D R$, makes moving true deletions on the unused physical
slots, and leaves an error of effective partition rank
$D(w+R/L_*)$ modulo the ideal on the unused raw slots. The latter
ideal is generated by the old factors there and $D R$ moving
proper physical factors on those slots (a support may be the whole
unused set). All bounds here can be taken uniform for $w\le R$,
with $D=D_{p,d}$ independent of training and upper slopes. If
$w>R$, the whole current $A_h$ is paid for by $w$ using any one
of its native supports and no local deletions are needed. The
certificate comes before additional training or anchor quotients.

Fix $I\in P$. Work in $W_I/\mathfrak a_I$, and write $U,V$ for
two independent samples of the image of $U_h^I$. For a fixed training
span $Z$ and $u\ge0$ let $a_u(U;Z)$ be the minimum image dimension
of $U$ on quotienting by $Z$ and the degree-$I$ component of the
ideal of up to $u$ moving strict-subblock factors. Set
$\mu_u(Z)=\mathbb E_U a_u(U;Z)$. Start with $Z=0$, $u_0=0$.
If
\[
 \mu_{u_t}(Z)-\mathbb E_V\mu_{u_{t+1}}(Z+V)>\beta R,
 \qquad u_{t+1}=u_t+\lceil DR\rceil ,
\]
choose one support realizing that drop and adjoin its ordinary
support vectors to $Z$. Each continuation lowers a number in $[0,R]$
by more than $\beta R$, so training stops after at most
$1+\lfloor1/\beta\rfloor$ samples (if $R=0$ the target is zero).
At the stopping index take a minimizing ideal for $a_{u_t}(U;Z)$.
In the quotient by this ideal, $Z$, and \emph{any} subsequent
local ideal of budget $DR$, the images $\bar U,\bar V$ obey
\[
 \dim(\bar U\cap\bar V)
     \le a_{u_t}(U;Z)-a_{u_{t+1}}(U;Z+V).
\]
Indeed $\dim\bar U\le a_{u_t}(U;Z)$, whereas its image after
also dividing by $\bar V$ has dimension at least the second minimum.
The right side is nonnegative and has expectation at most $\beta R$;
the later deletion may depend on both samples. Training costs
$O_\beta(R)$ fixed factors. Its minimizing deletions cost
$O_{p,d,\beta}(R)$ moving strict subblocks and pass to later types.

For independent uniform $h,a$ the pair $h,h+a$ is independent
uniform, so the last intersection bound applies with
$U=U_h^I,V=U_{h+a}^I$. Also $\mathbb E_{h,a}w=3e$. By averaging the
sum of the two quantities divided by their respective mean bounds,
fix a single $a$ with conditional mean bounds $2\beta R$ and $6e$;
a zero-mean quantity vanishes almost surely. Add the support of
$A_a$ on a distinct $I'\in P$ to the fixed list, using at most $R$
factors. For each $h$ with $w\le R$ form the certified local
quotient, with the additional training span and minimizing deletions
in $I$, and the anchor support in $I'$. The anchor is now zero.
Choose a linear map in $I$ killing $\bar V$ and preserving a
complement of $\bar U\cap\bar V$ inside $\bar U$ (take its image in
that complement). Its effect on $A_h$ costs at most
$\dim(\bar U\cap\bar V)$ effective slices, as seen from
$A_h$'s own support. The shifted term is zero. On each other
occupied mode project onto the image of its current $U_h^K$.
These projections preserve the effective partition products;
coefficients of the unused ideal retain each of their actual unused
generators. The projected relation now gives $A_h$ modulo the
occupied kernels and true unused deletions, with effective error
rank at most $D(w+R/L_*)+\dim(\bar U\cap\bar V)$.

At this point include the term $(1-P)\bar A_h$, where $P$ is the
projection killing the shifted image, as the already counted
intersection slice error. The identity is now for the whole
$\bar A_h$ in the native quotient before that projection. In the
following kernel calculation use the occupied quotient maps on
$U_h^K$, without composing with $P$.
Lift using a separate section into $U_h^K$ in each occupied mode
and one section on each unused raw slot. At no point do we apply
a general section on a fused group of unused slots to a small
partition product. The kernel of the product of the occupied maps
on $\bigotimes U_h^K$ is the sum of their one-mode kernels times
all the other supports, by tensoring splittings. Each such mode's
kernel lies in the sum of a fixed native ideal and the moving
strict-subblock ideal; an arbitrary linear splitting on that
one mode alone splits these alternatives. Fixed parts are now fixed ideal terms. When a section in unused
physical slots lifts the restriction of a genuine old generator,
replace the lift by that original generator. Their difference is
in the ideal of the already counted true unused deletions. All
multipliers of one such deleted unary may be grouped. A moving generator on a strict subblock retains all
other occupied supports, and replaces this one by the strict
subblock. A moving factor from the unused ideal gives a new disjoint
occupied block, retaining all existing supports. True unaries in
either type and terms from restoring true unused deletions can enter
the ordinary unary pool. The remaining new types have strictly
larger $\Phi$. The lifted effective errors have the same proper
partition cuts in the original raw variables, obtained by replacing
each label by its whole occupied block. Every new nonunary support
and every unary pool has dimension $O_{p,d,\beta}(R)$ uniformly in
$h$. The high-$w$ branch costs at most $w$ in mean accounting.

Treat all target types of the same least remaining $\Phi$ on the
same pre-training table and then unite their fixed lists. Merging
terms of equal new type takes sums of their native supports, at a
bounded cost since all support patterns are on $[d]$. If several
true unaries occur in one promoted term, choose one for its unary
pool. The resulting stage has
\[
 e_{\rm new}\le C_{p,d}\bigl(e+\beta R+R/L_*\bigr),
 \qquad R_{\rm new}\le C_{p,d,\beta}R .                 \tag{H}
\]
The coefficient of the previous error is uniform in $\beta$. The upper slopes have no
effect on either constant. Iterate over the finite ordered types.

\paragraph{The unary stages.}
At depth $k$ the remaining true unary components are grouped by
sets $S$ of size $k$, each supported on spaces of dimension at most
$R$ in every slot of $S$. A different set of the same size has
a supported slot outside $S$, so all its terms supply $O_d(R)$
outside-$S$ unaries. Process each $S$ on the same pre-training
product. The signed triangle of its component is itself supported
in all modes of $S$ with total dimensions per mode at most $3R$.
The restriction estimate for unary supports gives its expression as outside-$S$ true
slices of support dimension $O_{p,d}(R)$ plus effective error
$O_{p,d}(w+R/L_*)$ plus fixed terms with a fixed factor disjoint
from $S$. This is a physical identity. If $w>R$ one may again
charge the whole current component to $w$. In a slot $i\in S$
train on the physical unary supports by the preceding proof with
$u_{t+1}=u_t=0$: after the restriction estimate no subsequent deletions in $S$
are required. This gives a fixed unary training span and the
same mean intersection bound with the shifted support. Fix $a$
by the same averaging. For $k\ge2$, add the support of $A_a$ on
a different $i'\in S$ as fixed unaries and quotient there. For
$k=1$, $A_a$ has a complementary column space of dimension
$\le R$ on $[d]\setminus S$. Add a basis of that space as fixed
factors. In this case keep the anchor expression as a fixed ideal
term while projecting the singleton mode. No projection of the
complementary group of slots is made.

Kill the shifted support in $i$ retaining the current one up to
intersection as above, and project the other slots of $S$ to the
current support images. Fixed factors disjoint from $S$, including
the complementary anchor factors, are preserved in their terms.
Lift each of these $S$ modes separately. The only newly quotiented
physical directions in $S$ came from fixed training or anchor
unaries, so the restoration kernels belong to the enlarged fixed
ideal. Every outside-$S$ term now has all its $S$ supports as
well as one more outside unary support; choose one such new slot and
group by the resulting $(k+1)$-set. At $k=d$ there are no such
terms. The error and uniform support recurrences are exactly (H).

\paragraph{Canonical tables and parameter choices.}
Between stages normalize the enlarged fixed ideal to the selected
upper slopes. The effective fixed ideal only enlarges, including
when its fixed unaries are imposed. On every ambient image label
in the previously decoded table, choose a presentation minimizing
ordinary error subject to the new allowed support types and their
uniform dimension caps, with a fixed deterministic tie rule; the
bare error-only presentation always exists. The constructions just
proved certify a feasible presentation with the stated mean error
on the actual pencil. Hence the canonical table has at most that
mean error. Its remaining support types and caps are public and its
row at an ambient label is determined by that label and the
already decoded dictionary. This is needed in subsequent training:
on the direct sum of hidden samples two labels with the same
ambient image must decode to the same supports. All tests giving
fixed factors use only a bounded number of training or anchor
image labels. Local triangle data are moving data.

There are $N=N(d)$ stages. Write $C\ge1$ for the largest of the
error coefficients in (H), including bounded sums over simultaneous
targets and initialization constants as necessary. If initial
maximum relative rank is $v\ge1$, choose the balanced-cut accuracy
so $C^N e_0\le v/12$. This determines a uniform $R_0/v$.
Recursively, after $R_j/v$ has been bounded independent of upper
slopes, choose $\beta_j>0$ such that
$C^{N-j}\beta_j R_j\le v/(12N)$, then use (H) to bound $R_{j+1}/v$.
Finally choose all upper slopes beyond their fixed thresholds with
$\sum_{j<N} C^{N-j} R_j/L_*\le v/12$. All choices depend only
on $p,d$. Iterating (H) leaves terminal mean relative partition rank
at most $v/4$. Subadditivity in the enlarged fixed quotient gives,
for every $h$,
$\operatorname{pr}_{\rm rel}T_h
\le\mathbb E_a(\operatorname{pr}_{\rm rel}T_a+
                 \operatorname{pr}_{\rm rel}T_{h-a})\le v/2$.
For $v<1$ the pencil is already zero in the quotient. All ordinary
fixed additions over these stages therefore cost $O_{p,d}(v)$,
with the separate charges for normalizing old directions as accounted
for in the fixed ledger.

\subsection{Iteration and random subspaces}\label{scaleiteration}
At a halving, the list of fixed native supports from plane
compression and the fixed training and shift supports are ordinary
additions with total cost $C_{p,d}v$. Working tests for a triangle
can use any further moving deletions; these do not pass to the
fixed ideal. Normalize the enlarged fixed ideal to the chosen
slopes between stages. For a failed $t$-plane in degree $i$,
the strictly lower-dimensional tensor theorem on its support
places it in lower ideals for $C_{p,d}t$ ordinary additions, plus
lower cleanup costs tied to permanently lost lower directions.
Drop the captured basis directions; their effective ideal only
enlarges. A true unary is retained as a physical restriction and
lifts as one original fixed unary. Counting formal initial and
new directions, each charged direction in degree $i$ is permanently
lost at most once; its replacements are strictly smaller in degree.
Thus across any number of halvings the number of total fixed
generators ever created in a grade is at most its ordinary new
input count plus fixed constants times all losses in higher grades.
Descending through $d-1,\ldots,2$ bounds the aggregate of cleanup
costs by $O_{p,d}(\sum v+\#\mathrm{initial\ old})$. Equivalently one
may leave extra relative normalization costs as debits against
individual discarded old directions. To see this with changing bases, at grade $I$ retain
initial labels first modulo the final strict lower ideal, which grows monotonically.
The space of initial combinations finally absorbed in strictly smaller degrees has dimension $z_I$.
In all intermediate row reductions a loss either consumes an added dimension
at this grade or removes an independent member of this initial kernel.
Consequently the nonold additions and restrictions over the entire run are
$O_{p,d}(\sum v+\sum_I z_I)$, by descending degree. If the starting slopes
$L_I$ are free to be larger than the thresholds used inside the run,
every member of that initial kernel lifts with original relative strength
$O_{p,d}(\sum v+\sum_I z_I)$: keep all initial lower factors for free and
pay once per added lower factor or deleted unary. Summing the slope inequalities
and absorbing gives $\sum z_I=O_{p,d}(\sum v)$, independently of the
sizes of the starting lists. For an arbitrary initial list keep the debits
on individual lost directions instead. This more precise formulation
allows a higher-order caller to charge them only once. Starting with
the empty ideal gives total fixed size $O_{p,d}(r)$, including all
true unary costs, for a pencil of maximum partition rank $r$.

For a fixed current public dictionary, use canonical decompositions
of each ambient image label into its raw or new packing pieces,
minimizing its residual rank among the established support bounds;
in the actual hidden space the proven decomposition exists and this
rule can only improve its error. Fix a deterministic tie-breaking
rule on all finite spaces and on all paths. The bounded-plane anchors,
independent-intersection training samples, and shift anchors therefore
encode all ordinary fixed additions in one halving using at most
$C_{p,d}$ ambient image labels and a bounded tuple of bounded-alphabet
choices. In particular each trained native span is the native component
at its sampled label in the already decodable table, even though the
sample was selected using the hidden subspace law. Regularization of the
fixed ideal thereafter is a deterministic function of those additions.
On a posterior law on subspaces of a $b$-dimensional label space,
one fixed transcript hence covers probability at least
$p^{-C_{p,d}(1+b)}$.

For initial cap $r\ge1$, at step $j$ use $r_j=r2^{-j}$ and
$m_j=\lceil2^{j/2}\rceil$. Take $m_j$ independent copies from the
retained posterior and contract their sum space, whose relative cap
is $m_jr_j$, by $\lceil\log_2(2m_j)\rceil$ halvings. The resulting
fixed transcript on that sum occurs with probability at least
$p^{-C_{p,d}(1+b)(1+\log(2m_j))}$; its successful dictionary then
has individual relative cap $r_j/2$ for each copy. The corresponding
single-copy events obey the following bound. Fix the dictionary $D$
of this transcript. If $E_D(K)$ denotes the event
$\max_{a\in K}\operatorname{pr}_{(D)}T_a\le r_j/2$, joint success
implies $E_D(K_i)$ for each copy $K_i$. Under the product of the
current posterior laws these events for the fixed $D$ are independent,
so $\Pr(E_D(K))^{m_j}$ is at least the probability of the transcript.
This gives the required $m_j$-th root before any further conditioning. Use that event to condition the single-copy law
for the next scale. Because $\sum_j(1+j)2^{-j/2}<\infty$, the
cumulative log loss is $O_{p,d}(1+b)$. Stop at $r_j<1$; sums of costs
are $O_{p,d}(1+r)$ by the same series for $\sum_jm_jr_j$ and the
descending cleanup ledger. All transcript labels lie in the original
ambient label space, including those for a sum; a direct-sum
parameter used to sample the latter pencil is decoded only by its
ambient image. This random-capture argument uses the combinatorial
rank and chart inputs and no scalar inverse hypothesis.
 For the deterministic mean version take the maximum initial rank
to be at most twice the mean, by the same averaging on $a,h-a$.
This completes Theorem~\ref{pencil} in arity $d$ from the strictly smaller
arity inputs and Theorem~\ref{algebra} in arity $d$.

\section{Degree reduction for a family of partial equations}\label{chart}
Fix $d$ raw slots and a degree bound $2\le l\le d<p$; all constants here may depend on $p,d$. On $q$ physical slots call $\mathcal R_q$ the following assertion. If $H$ is a random subspace of a fixed $b$-dimensional label space, the label-to-$q$-tensor map is fixed and linear, and every member in every realized subspace has partition rank at most $r$, then one list of $O_{p,q}(1+b+r)$ fixed proper factors contains its image in its ideal on an event of probability $p^{-O_{p,q}(1+b+r)}$. Here probability refers to the original law of $H$; the assertion can be applied afresh to any posterior law. For $q=2$, proper factors are linear forms in the two slots. Theorem~\ref{pencil} at order $q$ implies $\mathcal R_q$. The larger bound allowing $b+r$ in both estimates suffices.

\begin{proposition}[Simultaneous interpolation]\label{interpolation}
Assume $\mathcal R_q$ for $2\le q\le l$. Write $U=\bigotimes_{i=1}^d V_i$.
For each index $e$ let there be at most $r$ multilinear equations
$E$ on nonempty subsets $I\subseteq[d]$ of size at most $l$.
There is a distribution of linear maps $\psi_e:U\to U$ with the
following properties.
\begin{enumerate}
\item $(E\otimes1_{I^c})\psi_e=0$ for every equation. On a pure input
the output is a sum of at most $C_d$ pure tensors.
\item For any extra vector space $W$ and any $(d+1)$-linear form $T$
on the $V_i,W$, one has
$\operatorname{pr}(T-T\circ(\psi_e,1_W))\le C_{p,d}r$.
\item Let the index have any law. For any fixed $m$ and any jointly
distributed $m$ pure inputs independent of $e$ and the chart randomness,
apply the same $\psi_e$ to all $m$ inputs. The law of their images
together with $e$ is dominated by $p^{C_{p,d,m}(1+r)}$ times
$\operatorname{law}(e)\otimes\sigma_m$, for a probability law $\sigma_m$
on $U^m$ independent of $e$.
\end{enumerate}
The conclusions include equations on all $d$ inputs when $l=d$.
\end{proposition}
\begin{proof}
For $r=0$ take the identity. In each positive-rank application a cost $O(1+r)$ may thus be written $O(r)$. Put $V=\bigoplus_{i\le d}V_i$. View the equations as ordinary polynomials on $V$ and take $\mathcal S_0$ their linear span. The anchors $a$ initially retained are their common zeros and have ambient density at least $p^{-r}$. To see the density bound, when adding an equation fix all but a variable in its support. On each nonempty fiber of the preceding equations the remaining variable is in a subspace; the new homogeneous linear equation retains at least $1/p$ of that fiber.

For each $i=0,\ldots,d-2$ construct $\mathcal S_{i+1}\supseteq\mathcal S_i$ as follows. At the start $\dim\mathcal S_i=O(1+r)$, the degree is at most $l$, and the current uniform anchor event has density $\rho=p^{-O(1+r)}$. Each of the finitely many operations below preserves these bounds with new fixed constants. Start an inner descent with $\mathcal B_l=\mathcal S_i$. For $q=l,l-1,\ldots,2$ the fixed space $\mathcal B_q$ consists of polynomials of degree at most $q$. For $Q\in\mathcal B_q$ put $\mu_Q=\Pr_a[dQ_a=0]$ for an unrestricted uniform $a$. Let $T_Q=D^qQ$ be its constant $q$th derivative. The inequality
\[
 \mu_Q^{2^{q-1}}\le b(T_Q)
\]
follows by writing $\mu_Q=\mathbb E_{v,a}e_p(dQ_a(v))$, applying the $q-1$ iterated Cauchy--Schwarz difference estimate as a function of $a$ at fixed $v$, and using Jensen. For $q=2$ the first difference bound is $|\mathbb E g|^2=\mathbb E_{a,h}\Delta_h g(a)$. Since $q<p$, these derivatives give the usual polar of the top homogeneous part. Discard the anchors where some $Q$ with $\mu_Q<\rho/(2p^{\dim\mathcal B_q})$ is critical. This discards at most $\rho/2$ ambient mass. Each top polar of the resulting kernel $K_q(a)=\{Q\in\mathcal B_q:dQ_a=0\}$ has partition rank $O(1+r)$ by Chen--Ye. This includes the zero polar in degrees below $q$.

Apply $\mathcal R_q$ with the current conditional distribution of $K_q(a)$ and the fixed map $Q\mapsto T_Q$. Diagonalize every fixed proper factor on $V$ to give homogeneous forms $D_j$ of degrees in $[1,q-1]$. On the retained event all $Q\in K_q(a)$ belong to the fixed subspace $K_*\subset\mathcal B_q$ consisting of those whose homogeneous degree-$q$ component (possibly zero) is in $(D)$. Division by $q!$ is legitimate. Use a linear section of the finite-dimensional homogeneous multiplication map to choose multipliers $M_{Qj}$ (of degrees $q-\deg D_j$) linear in $Q\in K_*$. Thus $Q=Q_{<q}+\sum_jD_jM_{Qj}$. Retain one vector of values $d_j=D_j(a)$ of largest current probability, at cost at most $p^{\# D}$. Define
\[
 R_Q=Q_{<q}+\sum_j d_jM_{Qj},\qquad
 \mathcal B_{q-1}=\langle D_j\rangle+\{R_Q:Q\in K_*\}.
\]
This fixed space has dimension at most $\#D+\dim\mathcal B_q$ and degree at most $q-1$. For $Q\in K_q(a)$ the elementary identity
\[
 Q(y)-Q(a)=\sum_j(D_j(y)-d_j)(M_{Qj}(y)-M_{Qj}(a))
              +A_Q(y)-A_Q(a),\qquad
 A_Q=R_Q+\sum_jM_{Qj}(a) D_j
\]
has $A_Q\in\mathcal B_{q-1}$ and $dA_{Q,a}=dQ_a=0$. Thus the \emph{same} test for the differential at the anchor applies at the next inner level. Finally set $\mathcal S_{i+1}=\sum_{q=1}^l\mathcal B_q$. Repeat the outer construction on this enlarged space, always retaining the current anchor event.

For a final anchor take the square-free jet $y=a+\sum_{\varnothing\ne J\subseteq[d]}t_J v_J$, $t_j^2=0$. For $|J|=k$ require $[t_J]Q(y)=0$ for all $Q\in\mathcal S_{d-k}$. At degree one choose $v_{\{j\}}$ by projecting the raw $x_j\in V_j$ into $\ker d\mathcal S_{d-1,a}$. At degree $k\ge2$ put $i=d-k$ and compute the $t_J$ discrepancy from the terms already chosen. For critical $Q\in\mathcal S_i$, at each inner level the first factor $D_j(y)-d_j$ in the displayed product has all coefficients of orders $1,\ldots,k-1$ zero, since $D_j\in\mathcal S_{i+1}$. Its constant term and the constant term of the other factor vanish as well. The discrepancy is therefore unchanged on replacing $Q$ by $A_Q$. Iteration reaches a degree-one polynomial whose differential is zero, hence a constant. The discrepancy vanishes on the entire kernel of the differential $\mathcal S_i\to V^*$. Duality gives the required correction $v_J$ by a linear section of $v\mapsto (Q\mapsto dQ_a(v))$. The section is fixed for the anchor and $i$, so by induction $v_J$ is multilinear in its $J$ raw variables. This finishes the construction for all $k$.

For each nonempty $J$ choose a list of $M=O_{p,d}(1+r)$ independently
uniform vectors in $V$, using the same length for every equation index
and every anchor. Condition on their images spanning the image of the
differential used for $J$. For image dimension $b$ it suffices to
take $M\ge b+3$: the probability that all $M$ vectors annihilate a
given nonzero image functional is $p^{-M}$, and there are fewer than
$p^b$ such functionals. Choose a section into the span of the list.
Thus $v_J$ for $|J|>1$, and $v_{\{j\}}-x_j$ for singletons,
are corrections in the corresponding spans. Fix tie-breaking for
these sections independently of all raw inputs.

Set $\psi_e(\bigotimes_i x_i)=[t_{[d]}]\bigotimes_i y^{(i)}$,
where $y^{(i)}$ is the $V_i$ component of the jet. This expression
is multilinear in the $x_i$. Each allocation of the indices $[d]$
to the $d$ components gives one pure tensor, so their number depends
only on $d$. For an original equation $E$ supported on $I$, the
jet $E(y)$ is zero: its constant coefficient is zero at the anchor,
and the coefficient at each nonempty $J$ vanishes since
$E\in\mathcal S_0\subseteq\mathcal S_{d-|J|}$. The partial contraction
of the output is therefore $[t_{[d]}]E(y)\bigotimes_{i\notin I}y^{(i)}=0$.
In the difference from the original pure tensor every term contains
a correction indexed by some $J\ne\varnothing$. Expanding that
correction in its public list costs at most $M$ partition products.
The variables of $J$ occur on one side of the partition and the extra
output slot on the other. This proves the asserted distortion, using
the identity chart when $r=0$.

For joint domination at $m$ queries, the reference sampler first
draws the full raw tuple with its prescribed law, an independent
unrestricted uniform anchor, and all public lists without conditioning.
For each query and each correction it draws a vector from the relevant
span using $M$ independent uniform coefficients. It then forms the
same jet coefficient as above. This law does not depend on $e$.
Conditional on any $e$, restricting the anchor costs at most
$1/\rho_{\rm final}=p^{O_{p,d}(1+r)}$. The spanning conditions cost
a bounded factor uniformly for every retained anchor. Given the
anchor, lists and raw tuple, each actual correction is prescribed,
and the reference draw attains it with probability at least $p^{-M}$.
The reference draws for all these positions are independent, even
when some raw queries coincide. Thus a single shared actual chart,
evaluated at the entire tuple, is dominated by the reference sampler
with factor $p^{O_{p,d,m}(1+r)}$. Averaging in $e$ proves the joint
assertion.
\end{proof}
At arity $d$ the coordinate theorem and the pencil theorem have
already been proved using interpolation at smaller arities.
Proposition~\ref{interpolation} therefore closes the induction at $d$.

\section{Affine fitting and the scalar inverse induction}\label{scalarproof}
\subsection{Fitting an affine tensor field}
\begin{proposition}\label{affinefit}
Let $2\le j<p$, $p\ge5$, and let $V_1,\ldots,V_j,G$ be finite
$F$-spaces. Let $H\subseteq G$ and let $(T_h)_{h\in H}$ be an
arbitrary table of $j$-linear forms. Let $0<\theta\le1$ and $r\ge0$. Suppose that at least
$\theta |G|^3$ additive quadruples in $H$ have defect of partition
rank at most $r$. Put $B=1+r+\log_p(1/\theta)$. There is an affine
map $P:G\to\bigotimes_{i=1}^j V_i^*$ and $H'\subset H$ such that
\[
 |H'|/|G|\ge p^{-C_{p,j}B},\qquad
 \operatorname{pr}(T_h-P(h))\le C_{p,j}B\quad(h\in H').
\]
\end{proposition}
\begin{proof}
Let $j\ge2$, $d=j-1$, $U=\bigotimes_{i=1}^d V_i$ and $W=V_j$.
Write $\mathcal E$ for the set of qualifying quadruples and
$\alpha=|\mathcal E|/|G|^3\ge\theta$ for its actual ambient density.
For $e=(a,b,c,d')$ with $a+b=c+d'$ the defect is
$\Df_e T=T_a+T_b-T_c-T_{d'}$. Each quadruple has ambient mass
$|G|^{-3}$. We continue to use $B=1+r+\log_p(1/\theta)$.
In each of the at most $r$ partition products
for a designated defect take the factor omitting $W$. The chart of Section~\ref{chart} (the unary projection of Section~\ref{start} if $d=1$) applied to those partial equations gives an $e$-dependent
multilinear probe $\psi$, exact on $\Df_e T$ at every point.
It changes any $j$-tensor by partition rank at most $D$, and costs at
most $p^D$ in joint domination for a single raw point or any three
raw points, where $D=O_{p,j}(B)$ by Theorem~\ref{pencil} and Section~\ref{chart}. We prove an affine prediction
on ambient density $p^{-O_{p,j}(B+D)}$ with rank error $O_{p,j}(B+D)$.
The proof works with any such chart and any $D\ge1$.
More explicitly, the multilinear probe is a linear map
$\psi:\bigotimes_{i\le d}V_i\longrightarrow\bigotimes_{i\le d}V_i$,
evaluated at a pure raw input. For every $e$ there is a law of
$\psi$ conditional on $e$ under which
$\mathsf D_eT(\psi(u),\cdot)=0$ for every $u$; for every $T$ the
difference $T(\psi(\cdot),\cdot)-T$ has partition rank at most $D$.
For each raw experiment below let $Y$ be its tuple of corrected
probes from the same chart. The joint domination used below says that
there exists a probability law $\sigma$ on tuples, independent of
$e$, such that for every event $A$
\[
 \Pr[(e,Y)\in A]\le p^D(\operatorname{law}(e)\times\sigma)(A).
\]
Proposition~\ref{interpolation} gives this domination for the
same map at all positions of a tuple. This joint assertion is used
for a three-point test below.

At any fixed probe $v\in U$, write $M_h(v)=T_h(v,\cdot)\in W^*$.
Partition $\mathcal E_v=\{e\in\mathcal E:(\Df_eT)(v,\cdot)=0\}$
into cells labeled by affine maps $G\to W^*$. Fix an
ordering of these maps. At each stage choose a map capturing the
largest number of remaining first-label quadruples, breaking ties
by this ordering. Thus the partition at $v$ is fixed before any
chart or raw query is sampled. To bound the size of the cell, let
$a_0$ be the ambient density of the remaining quadruples. Keep the
first labels each incident to at least $(a_0/2)|G|^2$ of them.
Write $S$ for the kept labels. For $D=S,H$ and $\chi\in\widehat{W^*}$ put
$g_{D,\chi}(h)=\mathbf1_D(h)\chi(M_h(v))$, extended by zero. Let
$\Lambda_4(g_1,g_2,g_3,g_4)$ be the normalized average of
$g_1(a)g_2(b)\overline{g_3(c)g_4(d)}$ over $a+b=c+d$.
Orthogonality in $\chi$ counts exact quadruples and hence
\[
 \tfrac12a_0\le
   \mathbb E_{\chi}\Lambda_4(g_{S,\chi},g_{H,\chi},g_{H,\chi},g_{H,\chi})
   \le \left(\mathbb E_{\chi}\|g_{S,\chi}\|_{U^2}^4\right)^{1/4}.
\]
The second inequality follows by Fourier expansion on $G$ and
H\"older for the four Fourier coefficients, then H\"older in $\chi$:
$\|g_{H,\chi}\|_{U^2}\le1$. Another application of orthogonality
identifies the expectation on the right before taking the fourth
root with the density of exact quadruples with all four labels in $S$. Graph PFR then supplies the map on
$\gg_p a_0^{O_p(1)}$ of the ambient labels of $S$, which have the
required incidence. Remove all fitted first-label quadruples and
continue. For remainder mass $a$ relative to uniform $\mathcal E$ a
cell has relative mass at least $p^{-C_pB}a^{C_p}$, since
$a_0=\alpha a\ge\theta a$. Consequently cells of mass below $p^{-t'}$ together
have mass at most $p^{B-t'/C_p}$, by considering the first such cell.

Take a single random chart with $e$ uniform in $\mathcal E$.
For each raw $u$, use the unique cell at $v=\psi(u)$ containing
$e$, which exists by the defining partial contraction identity.
Once $(e,\psi)$ is fixed this prescription gives the same table
in every additivity experiment.
Write $C(u):G\oplus\F\to W^*$ for the linearization of that cell's affine
map, $\hat h=(h,1)$, and put $F_h=T_h\circ(\psi,1)$. For each of the
$d$ additivity experiments use three raw points equal in the other slots,
and taking values $x,x',x+x'$ in its distinguished slot, all underlying
variables uniform and independent. Also use the one-point experiment.
For a tuple of length $l=1$ or $3$, let $b_*$ be the relative mass of
the intersection of the selected cells, measured with respect to the uniform
law on $\mathcal E$. At a fixed reference tuple for which $e$ is independent,
the probability of admission at every position with $b_*<p^{-z}$ is at
most $l p^{B-t'/C_p}+p^{lt'-z}$: the first term covers a light marginal
cell and at most $p^{lt'}$ patterns remain. With $t'=z/(2l)$ and the
joint density bound, the actual tail is bounded by
$\min\{1,p^D(l p^{B-z/(2lC_p)}+p^{-z/2})\}$.
Integration in $z$ gives
$\E_{\rm actual}[-\log_p b_*]=O_p(B+D)$, since $l\le3$. Here admission is certain
under the actual law. The first labels represented in a joint cell
have ambient density at least $\alpha b_*\ge\theta b_*$ (each first label has at most $|G|^2$ incident quadruples) and satisfy exact equality
$F_h(u,\cdot)=C(u)(\hat h)$ at each tuple position. Thus for
\[
 g(u)=|G|^{-1}|\{h\in H:F_h(u,\cdot)=C(u)(\hat h)\}|
\]
one has $g(u)\ge\theta b_*$ in the first experiment. In test $i$,
$D_i C=C(u)+C(u')-C(u'')$ vanishes on all these $\hat h$ by
multilinearity of $F_h$, so its ordinary matrix rank is at most
$1-\log_p(\theta b_*)$. All experiments have the same marginal law of
$(e,\psi)$. Fixing one outcome by averaging gives
\[
 \E_u[-\log_p g(u)]+\sum_{i=1}^d\E_{\rm test\ i}\rk D_i C
       =O_{p,j}(B+D).
\]
Successively replace $C$ by a matrix table linear in slots $1,\ldots,i$,
applying mean-matrix stability in slot $i$ with its $i-1$ previously
linearized slots as side variables and all later variables fixed.
Each mean correction is $O_{p,j}(B+D)$: any subsequent triangle defect
increases in mean by at most three times the mean change, because the
three vertices each have uniform marginal. Thus one obtains a multilinear
table $A$ with $\E_u[\rk(C(u)-A(u))-\log_p g(u)]=O_{p,j}(B+D)$.

At fixed $u$, classify the labels in the defining set of $g(u)$ by the value
$(C(u)-A(u))(\hat h)$. By Cauchy--Schwarz two independent uniform labels
are in the same such class with probability at least
$g(u)^2p^{-\rk(C(u)-A(u))}$. On this event
$F_h(u,\cdot)-F_{h_0}(u,\cdot)=A(u)((h-h_0,0))$. Average in $u$, using
Jensen and the last mean estimate, and fix $h_0\in H$ by averaging.
The resulting affine $j$-tensor field
$P(h)=F_{h_0}+A(\cdot)((h-h_0,0))$ has
$\E_h\1_H(h)b(F_h-P(h))\ge p^{-O_{p,j}(B+D)}$, by averaging over $W$.
Threshold and apply Chen--Ye, then restore $T_h$ at cost at most $D$.
This proves the asserted affine prediction on the original labels.
\end{proof}

\subsection{From derivatives to a polynomial phase}
\begin{proof}[Proof of Proposition~\ref{scalarstep}]
Fix $s\ge4$, $p>s-1$, and set $j=s-2$, $k=1+\log_p(1/\delta)$. By the norm recursion there is $H$ of density at least $\delta^{2^s}/2$
on which $\|\Delta_h f\|_{U^{s-1}}^{2^{s-1}}\ge\delta^{2^s}/2$.
Hence for each $h\in H$ there is a classical $Q_h$ of degree at most
$j$ with $|\mathbb E_x\Delta_hf(x)e_p(-Q_h(x))|\ge
c_{p,s-1}(\delta^{2^s}/2)^{C_{p,s-1}/2^{s-1}}$.
Since $\|u\|_{U^j}\ge |\mathbb E u|$, these rows satisfy
\[
 \|\Delta_h f\e(-Q_h)\|_{U^j}^{2^j}\ge p^{-K},
 \qquad K=O_{p,s,c_{p,s-1},C_{p,s-1}}(k),\quad K\ge k.
\]
For example, with $c=c_{p,s-1}\le1$ and $C=C_{p,s-1}$ take
\[
 K=k+2^j\!\left(\log_p(1/c)+
       \frac{C}{2^{s-1}}\big(\log_p 2+2^s\log_p(1/\delta)\big)\right).
\]
It obeys $k\le K\ll_{p,s}(1+C+\log_p(1/c))k$.
Let $T_h$ be the
symmetric $j$th difference of $Q_h$, and $g_z=\Delta_{z_1}\cdots
\Delta_{z_j}f$. Expanding the indicated row norm gives
\[
 \E_{h,z,x}\1_H(h)\Delta_hg_z(x)\e(-T_h(z))\ge p^{-O_{p,s}(K)}.
\]
For fixed $z$, the Fourier expansion of $h\mapsto\E_x\Delta_hg_z(x)$
has coefficients $|\widehat g_z(\xi)|^2$ of total mass
$\|g_z\|_2^2\le1$. Its pairing with
$h\mapsto\1_H(h)\e(-T_h(z))$ is bounded in modulus by the largest
Fourier coefficient in modulus of the latter, hence by its $U^2$ norm.
Jensen to the fourth power, the additive quadruple formula, and
averaging over $z$ give
\[
 \E_e\1_{H^4}(e)b(\Df_eT)\ge p^{-O_{p,s}(K)}.
\]
Every supported quadruple has nonnegative physical bias. Thresholding
and Chen--Ye yield a designated set of density $p^{-O_{p,s}(K)}$ with
rank bound $O_{p,s}(K)$. The fit just proved therefore supplies an
affine $j$-tensor family $P(h)$ differing from $T_h$ by rank
$O_{p,s}(K')$ on $H'\subset H$ of ambient density $p^{-O_{p,s}(K')}$,
where $K'=O_{p,s}(K)$ by the base-field chart.

Average $P$ over the $j!$ permutations of its physical slots;
$p\ge s$ and symmetry of $T_h$ permit this at a factor $j!$ in rank.
Write $S_h(x)=P(h)(x,\ldots,x)/j!$. On $H'$, diagonalizing a
partition decomposition shows that $Q_h-S_h$ is a lower-degree
polynomial plus $O_{p,s}(K')$ products of two degree-$<j$ polynomials.
Expanding each product phase by
$\e(uv)=p^{-1}\sum_{c,d\in\F}\e(-cd+cu+dv)$ expresses
$\e(S_h-Q_h)$ with coefficient $\ell^1$ norm $p^{O_{p,s}(K')}$
in degree-$<j$ phases. These phases preserve the $U^j$ norm. By the
triangle inequality applied to
$\Delta_h f\e(-Q_h)=(\Delta_h f\e(-S_h))\e(S_h-Q_h)$, the row norm
with $S_h$ in place of $Q_h$ is at least $p^{-O_{p,s}(K')}$.
The other row norms are nonnegative, so their uniform mean to power
$2^j$ has this same lower-bound form.

Write $P(h)(z)=P(0)(z)+M(h,z)$ with $M$ $(j+1)$-linear. At fixed $z$,
$\E_{x,h}\Delta_hg_z(x)\e(-M(h,z))=
|\E_x g_z(x)\e(-M(x,z))|^2$. Thus the phase $\e(-P(0)(z))$ can be
discarded by the triangle inequality. The unweighted test against $M$
has magnitude $\mu\ge p^{-O_{p,s}(K')}$.

Fix a transposition $\pi$ of two increments. Freeze the other
$j-1$ increments, write $g$ for the corresponding iterated derivative
of $f$, and write $J$ for the bilinear slice of $M$ in the two free
increments $h,l$. Change variables to $a=x$, $b=x+h$,
$c=2x+h+l$. This bijection preserves the uniform measure.
The four vertices are $a,b,c-b,c-a$. At fixed $c$ the vertex product is
$[g(c-a)g(a)]\overline{g(b)g(c-b)}$ and hence is separated in $a,b$. In the exponent $J(b-a,c-a-b)$ the mixed terms are
$(J-J^{\mathsf T})(a,b)$. The terms depending on a single variable
can be included in its vertex function. A bilinear phase kernel of
rank $v$, with normalized averages, has operator norm $p^{-v/2}$:
multiplication by the adjoint gives averaging on cosets of its left
kernel, times $p^{-v}$. The conditional cube mean thus has absolute
value at most $p^{-v/2}$ with $v=\operatorname{rank}(J-J^{\mathsf T})$.
Averaging the fixed increments and applying Cauchy--Schwarz gives
\[
 \mu^2\le (\mathbb E p^{-v/2})^2\le\mathbb E p^{-v}
                  = b(M-M^\pi).
\]
The last equality follows by averaging the two free variables. Chen--Ye
and telescoping through the permutations imply
$\prk(M-M_*)=O_{p,s}(K')$ for the full symmetrization $M_*$.
Put $Q(x)=M_*(x,\ldots,x)/(j+1)!$ and $u=f\e(-Q)$. Expanding
$\e(-(M-M_*))$ by the same product identity costs $p^{O_{p,s}(K')}$
in coefficient mass, and every resulting term is a product of
functions each missing an increment. In each weighted $(j+1)$-cube
of $u$, fix the base point. All vertex factors except the full vertex
also miss an increment. By successive Cauchy--Schwarz, a function on a product space
tested against a product of $1$-bounded functions each missing a
coordinate is bounded by its box norm. Apply this at fixed $x$ to
$u(x+\sum_i h_i)$. In the $2^{j+1}$st power of its box norm, choose
independent pairs $(h_i^0,h_i^1)$ and set
$y=x+\sum_i h_i^0$, $k_i=h_i^1-h_i^0$. The $k_i$ are uniform and
independent of the uniform $y$. The vertex corresponding to
$\omega\in\{0,1\}^{j+1}$ is $y+\sum_i\omega_i k_i$, with the
usual alternating conjugation. The box norm therefore equals
$\|u\|_{U^{j+1}}$. Therefore $\|f\e(-Q)\|_{U^{s-1}}\ge p^{-O_{p,s}(K')}$.
From the choice of $K$ and the bound $K'\ll_{p,s}K$, this gives
$\|u\|_{U^{s-1}}\ge p^{-A k}$ with
$A=D_{p,s}(1+C_{p,s-1}+\log_p(1/c_{p,s-1}))$ for a sufficiently
large finite $D_{p,s}$. Since $|u|\le1$, one final application
of the assumed $U^{s-1}$ theorem supplies $S$ of degree at most $s-2$ with
\[
 |\mathbb E f e_p(-(Q+S))|
 \ge c_{p,s-1}p^{-A C_{p,s-1}}\delta^{A C_{p,s-1}}.
\]
Both $j!$ and $(j+1)!$ are units because $p>s-1$, and $Q+S$ is classical
of degree at most $s-1$. This proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Start with the polynomial $U^3$ inverse theorem as stated in the introduction.
At $s=4$ we have $j=2$, $d=1$ and $p\ge5$. All partial equations for a
defect are unary. Project onto their kernel with a section in a
public span as in Section~\ref{start}. The difference of a two-tensor after
this substitution has matrix rank at most the codimension, and the
three projections at a raw query triple use at most three shifts
in the same public span. At $s=5$ the only additional tensor input
is $\mathrm{Ran}_2$. For $s\ge6$ use all $2\le q\le s-3$,
with $s-3<p$ and $p\ge5$. The several-side matrix estimate starts
with its zero-side version at $s=4$. These checks prove the same
induction from the single scalar base. At each step the hypothesis
$p>s-1$ implies the characteristic condition for every preceding
order. The prime $3$ occurs only at the base. No constant in
Proposition~\ref{scalarstep} depends on $n$.
\end{proof}

\appendix

\section{An additive approximation in mean matrix rank}\label{app:mean}
This appendix proves stability for an arbitrary table of matrices.
Appendix~\ref{app:pencils} proves the version with multilinear side
variables required in Proposition~\ref{affinefit}. Both proofs follow
\cite[Appendices A and B]{D5}.

\begin{lemma}\label{meanrank}
Let $G$ be a finite $\mathbb F_p$-vector space, $p\ge5$, and let $k$ be
any field containing $\mathbb F_p$. Matrices may be rectangular over $k$.
Write $\delta P(a,b)=P(a)+P(b)-P(a+b)$ and take uniform averages.
There is an absolute constant $C$ such that every family of matrices on $G$
has an additive family $T$ with
\[
  \mathbb E_h\operatorname{rank}(P(h)-T(h))
     \le C\,\mathbb E_{a,b}\operatorname{rank}\delta P(a,b).
\]
An additive family is $\mathbb F_p$-linear, even when $k$ is larger.
The fitted matrices take values in the full rectangular matrix space.
\end{lemma}

\begin{lemma}[Intersection of independent subspaces]\label{meanrankframe}
For independent random subspaces $A,B$ of a finite-dimensional
$k$-space with finite sampling support, put
$R=\mathbb E\dim A+\mathbb E\dim B$. For $0<\lambda<1$ a deterministic
subspace $D$ can be chosen with
\[
 \dim D\ll \lambda^{-1}R,\qquad
 \mathbb E\dim\big((A+D)/D\cap(B+D)/D\big)\ll\lambda R .
\]
The same conclusions, averaged over the conditioning variable, hold for
conditionally independent subspaces, with a space chosen for each
value of that variable.
\end{lemma}
\begin{proof}
Take $D_j$ to be the sum of $j$ independent copies of each
space and put $m_j=\mathbb E\dim((A+D_j)/D_j)$ for a fresh $A$.
The marginal dimension added by $A$ drops, after adjoining a fresh $B$,
by exactly $\dim((A+D_j)/D_j\cap(B+D_j)/D_j)$ in conditional mean.
Adjoining a further fresh copy of $A$ can only decrease that marginal
dimension. Thus the desired expectation for a fresh pair, also averaged
over $D_j$, is at most $m_j-m_{j+1}$. Average $0\le j<t$ with
$t=\lceil1/\lambda\rceil$, then select one of these sums $D_j$ by bounding the two nonnegative quantities together after normalization. If $R=0$, take $D=0$.
For conditionally independent spaces given $c$, the same construction
gives deterministic $D_c$ with both conclusions averaged over $c$.
Only finitely many $c$ occur. In particular the average dimension of
the image of $A\cap B$ modulo $D$ has the same upper bound. The latter
assertion survives any enlargement of $D$.

\end{proof}

\begin{lemma}[A contraction for odd symmetric matrices]\label{meanrankcontract}
All implicit constants in the error estimates below are absolute.
Let $0<\lambda<1$. Given a family of symmetric matrices
$P_h\in\operatorname{Sym}^2 V$, with $P_{-h}=-P_h$ and
$r=\mathbb E_{a,b}\operatorname{rank}(P_a+P_b+P_{-a-b})$, there
is an odd symmetric $P^*$ with
\[
 \mathbb E_h\operatorname{rank}(P_h-P^*_h)\le C_\lambda r,\qquad
 \mathbb E_{a,b}\operatorname{rank}\delta P^*(a,b)\le C_0\lambda r
\]
for an absolute $C_0$. Here $V$ is a finite-dimensional $k$-space
and the two tensor factors specify the row and column spaces.
\end{lemma}
\begin{proof}
For independent uniform $a,b$ set $K(a,b)=P_a+P_b+P_{-a-b}$.
Take independent uniform $u,a_0$ and put
\[
  F_u(a)=P_{a+u}-P_a,\quad G_u(b)=P_b-P_{b-u},\quad T=F_u(a_0).
\]
Both $F_u(a)-G_u(b)$ and $T-G_u(b)$ are differences of two
triangle defects, each with the original marginal law. Their expected
ranks are at most $2r$, and that of $F_u(a)-T$ is at most $4r$.
On the common annihilator of the row supports of $F_u(a)-T$ and
$G_u(b)-T$, the maps $K(a,b)$ and $K(a+u,b-u)$ coincide.
Before fixing $u,a_0$, the full images of $K(a,b)$ and $K(a+u,b-u)$
are independent conditional on $c=-a-b$, since the two pairs are
independent uniform representations of $-c$. Their common image
on the indicated annihilator lies in the intersection of those full
images.
Apply the conditional assertion of Lemma~\ref{meanrankframe} with accuracy $\lambda$ to these
images, obtaining $Y_c$ with mean dimension $O(\lambda^{-1}r)$.
Modulo $Y_c$, the mean dimension of the image of their intersection
is $O(\lambda r)$. Select one $u,a_0$ for which the sum of the two
mean row dimensions is $O(r)$ and the mean projected rank on their
common annihilator is $O(\lambda r)$, by normalized averaging.
Those two row spaces now define fields depending on $a,b$ separately.

Let $U_h$ be the sum of the three fields just obtained at $h$ and
at $-h$. Thus $U_h=U_{-h}$ and $\mathbb E\dim U_h\le C_1\lambda^{-1}r$.
For a uniform triangle with edge labels $h_1,h_2,h_3$ summing to zero,
write $K=\sum_iP_{h_i}$ and $A_i=U_{h_i}$. For each nonempty
proper $S\subset[3]$ we have
\[
 \mathbb E\operatorname{rank}
   (\pi_{\sum_{i\in S}A_i}\otimes\pi_{\sum_{i\notin S}A_i})K
       \ll\lambda r.
\]
Here $\pi_Z$ is the quotient map by $Z$. Indeed, each permutation
of the three labels has the same law, and transposition supplies
the reversed cuts since $K$ is symmetric.

\paragraph{Choosing a correction at one label.}
For $a,b$ independently uniform, set $A=U_a,B=U_b,C=U_{a+b}$ and
$M=(\pi_B\otimes\pi_C)K(a,b)$. Here $U_{a+b}=U_{-a-b}$.
The cut with $A+B$ on the left shows that the projection of the
first factor of $M$ away from $\pi_B A$ has mean rank $O(\lambda r)$.
The cut with $B$ on the left gives the corresponding second-factor
estimate away from $\pi_C A$. Choose any linear projections onto
$\pi_B A$ and $\pi_C A$ in the respective quotients. Applying both
projections to $M$ changes it by rank at most the sum of these two
projected ranks, by telescoping. Thus there is a lift $J(a,b)\in A\otimes A$
with
\[
   \mathbb E\operatorname{rank}(\pi_B\otimes\pi_C)(K(a,b)-J(a,b))
          \ll\lambda r.
\]
Fix the projections and sections for each pair $(a,b)$. The rank of
$J(a,b)$ is at most $\dim A$.

Take an independent uniform $t$. We compare the two lifts at $a$
using the cocycle identity
\[
 K(a,b)-K(a,t)=K(b,t-b)-K(a+b,t-b).
\]
Put $L=U_b+U_t+U_{t-b}$ and $R'=U_{a+b}+U_{a+t}+U_{t-b}$.
Under $\pi_L\otimes\pi_{R'}$ each term on the right has mean rank
$O(\lambda r)$. For $K(b,t-b)$ use the cut with $U_b+U_t$ on the
left and $U_{t-b}$ on the right. For $K(a+b,t-b)$ use $U_{t-b}$ on
the left and $U_{a+b}+U_{a+t}$ on the right. Both pairs of arguments
are independent and uniform. On the left side the same quotient
factors through $\pi_{U_b}\otimes\pi_{U_{a+b}}$ and through
$\pi_{U_t}\otimes\pi_{U_{a+t}}$, respectively. The two lift
estimates therefore give
\[
 \mathbb E\operatorname{rank}(\pi_L\otimes\pi_{R'})(J(a,b)-J(a,t))
        \ll\lambda r.
\]
Let $H(b,t)=U_b+U_t+U_{t-b}$. Then
$A=U_a$, $L=H(b,t)$ and $R'=H(a+b,a+t)$. Conditional on $a$, the
pair $(b,t)$ is uniform on $G^2$, as is the translated pair
$(a+b,a+t)$. Thus $(A,L)$ and $(A,R')$ have the same product law.
All three spaces have mean dimension $O(\lambda^{-1}r)$.
Use Lemma~\ref{meanrankframe} once on $(A,L)$ at accuracy $\lambda^2$.
This gives the fixed space $D$ used throughout the rest of the proof.
It has dimension $O(\lambda^{-3}r)$. Writing bars for images in
$\bar V=V/D$, its two properties used below are
\[
 \mathbb E\dim(\bar A\cap\bar L)=\mathbb E\dim(\bar A\cap\bar R')
       \ll\lambda r,\qquad
 \mathbb E\dim(\bar U_a\cap\bar U_b)\ll\lambda r .
\]
The second estimate follows from $U_b\subseteq L$.
For $M_0\in A\otimes A$ project $\overline M_0$ further by $\bar L$
and $\bar R'$ on the two factors. Its rank then does not exceed
$\operatorname{rank}(\pi_L\otimes\pi_{R'})M_0$, and the two kernels
on its supporting space $\bar A$ have dimensions
$\dim(\bar A\cap\bar L)$ and $\dim(\bar A\cap\bar R')$.
Applying this to $M_0=J(a,b)-J(a,t)$ gives
$\mathbb E\operatorname{rank}(\overline{J(a,b)}-\overline{J(a,t)})\ll\lambda r$.

\paragraph{Recovering the triangle defect.}
Put $B_t(h)=\overline{J(h,t)}\in\bar U_h\otimes\bar U_h$.
For $(h_1,h_2,h_3)=(a,b,-a-b)$, the original lift estimate
and the bound on $\overline{J(a,b)}-B_t(a)$ give
\[
 \mathbb E\operatorname{rank}(\pi_{\bar A_2}\otimes\pi_{\bar A_3})
       (\bar K-B_t(h_1))\ll\lambda r .
\]
Conditional on $t$ the triple of labels is uniform on
$h_1+h_2+h_3=0$, a law invariant under every permutation.
Thus the same estimate, still averaged over $t$, holds with
$(1,2,3)$ replaced by any ordering $(i,j,k)$. In each ordering
the two other terms $B_t(h_j),B_t(h_k)$ vanish in that quotient.
Consequently $E=\bar K-\sum_i B_t(h_i)$ satisfies, for every $j\ne k$,
\[
  \mathbb E\operatorname{rank}(\pi_{\bar A_j}\otimes\pi_{\bar A_k})E
       \ll\lambda r.
\]
Each pair of edge labels is independent and uniform. Thus
$\mathbb E\dim(\bar A_i\cap\bar A_j)\ll\lambda r$ for $i\ne j$ by
the second property of $D$. For any map $T_0$ and subspaces $B,C$
of its target,
\[
 \operatorname{rank}T_0\le \operatorname{rank}\pi_BT_0+
   \operatorname{rank}\pi_CT_0+\dim(B\cap C).
\]
Indeed the quotient by $B\cap C$ embeds in the direct sum of the
two quotients. Fix $j$ and take $T_0=(\pi_{\bar A_j}\otimes 1)E$
as a map into the second factor. Use the inequality with $B,C$
the other two edge spaces. The last display of projected rank bounds
controls both ranks on the right, and the pair-intersection estimate
controls the third term. Hence
$\mathbb E\operatorname{rank}(\pi_{\bar A_j}\otimes 1)E\ll\lambda r$.
Now view $E$ as a map into the first factor and use the same inequality
with $B=\bar A_1,C=\bar A_2$. The two ranks were just bounded and
$\mathbb E\dim(\bar A_1\cap\bar A_2)\ll\lambda r$, giving
$\mathbb E\operatorname{rank}E\ll\lambda r$. In other words,
\[
 \mathbb E_{h_1,h_2,t}\operatorname{rank}
     \textstyle\sum_i(\bar P_{h_i}-B_t(h_i))\ll\lambda r .
\]
Here $t$ is independent of the base triangle. Select one $t$ by
averaging, and use a linear section $\sigma:V/D\to V$ to define
$F_h=(\sigma\otimes\sigma)(\bar P_h-B_t(h))$.
The triple sum has the same bound after lifting. Also
\[
 \mathbb E_h\operatorname{rank}(P_h-F_h)
  \le 2\dim D+\mathbb E\dim U_h\ll\lambda^{-3}r .
\]
Take the symmetric parts of all $F_h$. The mean ranks of their
triangle sums and their distances from the symmetric inputs $P_h$
increase by at most a factor two. Then set $P^*_h=(F_h-F_{-h})/2$
using these symmetric $F_h$. The distance again increases by at
most a factor two. Its additive defect is half the difference of the triple sums for
$(a,b,-a-b)$ and $(-a,-b,a+b)$, giving the claimed $C_0\lambda r$.
The number of rank inequalities used above is absolute. In the only application of Lemma~\ref{meanrankframe} to spaces of mean dimension $O(\lambda^{-1}r)$ we used accuracy $\lambda^2$. Thus the coefficient of $\lambda r$ is independent of $\lambda$ and of the dimensions.

\end{proof}

\begin{proof}[Proof of Lemma~\ref{meanrank}]
For any symmetric starting field $Q$, the identity
\[
 Q(h)+Q(-h)=\delta Q(h,z)+\delta Q(-h,h+z)
\]
gives a mean rank bound $2r_0$ with
$r_0=\mathbb E\operatorname{rank}\delta Q$. Its odd part differs by
mean rank at most $2r_0$ and has mean defect rank at most $2r_0$
by directly subtracting $\delta Q(-a,-b)$ from $\delta Q(a,b)$.
Choose $\lambda$ once so that $C_0\lambda\le1/2$.
Apply the contraction repeatedly on the same finite group. The
successive field changes have summable mean ranks $O(r_0)$.
Once the mean defect rank is smaller than $|G|^{-2}$ it is zero
identically since every nonzero rank is at least one. This yields
the additive symmetric field. If $r_0=0$ no change is needed.
For rectangular $Q$, embed it as the off-diagonal block of
$\left(\begin{smallmatrix}0&Q\\Q^\top&0\end{smallmatrix}\right)$. This doubles
all defect ranks. Restrict the fitted additive symmetric
field to the original block, which can only decrease the error rank.
\end{proof}
\section{Linear side variables}\label{app:pencils}

Let $X=(X_1,\ldots,X_n)$ and $k=\mathbb F_p(X)$. For a matrix $M$
over $k$ write $r(M)$ for its rank over $k$.
A linear pencil is a matrix whose entries are homogeneous linear
polynomials in $X$ with coefficients in $\mathbb F_p$.

\begin{lemma}\label{pencilrank}
Let $G$ be a finite $\mathbb F_p$-space, $p\ge5$, and let $P_h$ be a
linear pencil for each $h\in G$. There is an additive family $T_h$ of
linear pencils of the same size such that
\[
  \mathbb E_h r(P_h-T_h)\ll \mathbb E_{a,b}r(\delta P(a,b)).
\]
The same assertion holds with $r$ on both sides replaced by the mean
matrix rank at $X\in\mathbb F_p^n$. The constants are independent of the dimensions and of $p\ge5$.
\end{lemma}

\begin{lemma}\label{pencilrankcompare}
A linear pencil $M$ satisfies
\[
  (1-1/p)r(M)\le \mathbb E_x\operatorname{rank} M(x)\le r(M).
\]
\end{lemma}
\begin{proof}
Choose a nonzero minor $g$ of order $s=r(M)$. Its degree is at most
$s$. At any $x$ its multiplicity is at least $s-\operatorname{rank}M(x)$,
by constant row and column reduction at $x$.

The multiplicity at a point is the least degree of a nonzero term in the Taylor expansion there. A nonzero polynomial of
degree $D$ over a field containing $\mathbb F_q$ has mean multiplicity
at most $D/q$ on $\mathbb F_q^n$. Indeed, let its degree in the last
variable be $j$. At a point in the remaining variables choose a
nonzero Taylor coefficient of the leading coefficient at order equal
to its multiplicity $u$. The corresponding Taylor coefficient of the
full polynomial has univariate degree $j$. Its root multiplicity plus
$u$ bounds the original multiplicity. Average first in the last
variable and apply induction to the leading coefficient, of degree
at most $D-j$. Applying this with $q=p$ to $g$ proves the assertion.
\end{proof}

We will need a degree bound for a subspace $B$ over $k$. Form a matrix whose columns are a basis of $B$ and list its maximal minors. Changing the basis multiplies the whole list by a common scalar. Clear the denominators and divide by the polynomial gcd to obtain a list of polynomials, unique up to a nonzero constant. These are its primitive Pl\"ucker coordinates. Write $H(B)$ for their greatest total degree. For a rational matrix $M$ use the subspace $\operatorname{graph}M=\{(v,Mv)\}$ and write $H(M)=H(\operatorname{graph}M)$. The coordinate list of a graph is, up to signs and zeros, the list of all minors of $M$, including the empty minor $1$. In particular $H(M)\le r(M)$ for a linear pencil.

A coordinate complement to a subspace is a complementary space spanned by some of the coordinate vectors. One exists by Gaussian elimination, even when the given subspace needs rational functions for its basis.

\begin{lemma}\label{pencilrankheight}
Suppose the pencils $P_h$ are odd and symmetric. Put
$r_0=\mathbb E r(\delta P)$. For $0<\lambda<1$ there is an odd symmetric
family $Q_h$ over $k$ such that
\[
 \mathbb E r(\delta Q)\le C_0\lambda r_0,\qquad
 \mathbb E \big[r(P-Q)+H(P-Q)\big]+\mathbb E H(\delta Q)
          \le F(\lambda)r_0 .
\]
Here $C_0$ is absolute and $F(\lambda)\ll\lambda^{-3}$.
\end{lemma}
\begin{proof}
We use the construction of Lemma~\ref{meanrankcontract}. We give the
degree estimates, using the notation of its proof.

Orthogonal complements permute the signed Pl\"ucker coordinates.
Intersecting with constant hyperplanes does not raise height. Keep
a maximal independent set of the restrictions of their covectors and
contract the Pl\"ucker vector by them. Exterior multiplication gives
$H(A\oplus B)\le H(A)+H(B)$ for disjoint spaces. For an arbitrary
sum choose a coordinate complement $J$ to $A\cap B$ and use
$A+B=A\oplus(B\cap J)$. Duality then gives the same bound for
$A\cap B$. Taking a constant linear image does not increase height,
as one first takes a coordinate complement to the intersection with
the kernel. Graphs of sums and compositions are fixed linear images of
constant sections of direct sums of graphs. Hence
\[
 H(M+N),\ H(MN)\le H(M)+H(N),\qquad H(M^\top)=H(M).
\]
The row and column spaces of $M$ have height at most $H(M)$.

For the product of a linear pencil $P$ with a rational matrix $N$ of
rank $b$ we need the sharper estimate
\[
                     H(PN),H(NP)\le 2H(N)+b.
\]
Split the graph of $N$ into its kernel and the graph over a coordinate
complement to the kernel. Each part has height at most $H(N)$.
On the second, of dimension $b$, apply $(v,w)\mapsto(v,Pw)$.
The entries of its $b$th exterior power have degree at most $b$.
Adding back the kernel proves the bound for $PN$, and transposing
proves it for $NP$.

The triangle defects and the two differences $F_u(a)-T,G_u(b)-T$
in Lemma~\ref{meanrankcontract} are linear pencils of mean rank
$O(r_0)$, so their mean heights are $O(r_0)$. In a sum of $j$ sampled
spaces the expected height is bounded by the sum of their expected
heights. The choice of each sum in Lemma~\ref{meanrankframe} can therefore preserve the required
rank, dimension and height bounds at once by minimizing the sum of
the three quantities divided by their respective bounds. A quantity
of mean zero vanishes. In the conditional selections this reasoning
applies for each value of the conditioning variable before averaging.
Fixing the shifts uses the same finite sum argument. Thus the spaces
$U_h$ have mean height $O(\lambda^{-1}r_0)$. The fixed space
$D$, obtained from sums of at most $O(\lambda^{-2})$ sampled spaces, has height
$O(\lambda^{-3}r_0)$.

For a quotient by a space $B$ choose a coordinate complement $C_B$.
The projection onto it along $B$ has graph $(B,0)+(C_B)_{\mathrm{diag}}$
of height at most $H(B)$. The image of $A$ is represented by
$I_B=(A+B)\cap C_B$, of height at most $H(A)+H(B)$.
For each triangular lift, take a coordinate complement $J$ to
$A\cap B$. The section $I_B\to A\cap J$ has graph
\[
      \{(b,a)\in C_B\oplus(A\cap J):a-b\in B\}.
\]
It has height $O(H(A)+H(B))$, by writing it as a constant section
and image of spaces already bounded. Extend this section by zero on
a coordinate complement to $I_B$ in $C_B$. Do the same for the
other tensor factor. The lift $J(a,b)$ obtained by applying these
sections and the quotient projections to the triangle defect $K$
has height $O(H(K)+H(A)+H(B)+H(C))$. Projecting both factors along
the fixed $D$ costs at most $2H(D)$. With the coordinate section
of $V/D$, the resulting lift of $B_t(h)$ thus has mean height
$O(\lambda^{-3}r_0)$ over $h,t$. Select $t$ preserving this bound
and the mean rank bound for the corrected triangle sums together.

The final correction involves the high-rank input $P_h$ through
$P_h-E P_hE^\top$, where $E$ is projection along $D$ onto a
coordinate complement. Expand using $E=1-\Pi$. Each summand contains
$P_h\Pi^\top$ or $\Pi P_h$, whose heights are
$O(H(D)+\dim D)$ by the product estimate. The other pieces of
the correction are the triangular lifts just bounded. The final
symmetrization adds the transpose of a correction, and taking the
odd part uses the corrections at $h,-h$. Finally $\delta Q$ is the sum of
$\delta P$ and three signed corrections. The two sums of sampled spaces cost $O(\lambda^{-1}r_0)$ and $O(\lambda^{-3}r_0)$, respectively. Every remaining term uses a fixed number of the displayed operations, giving $F(\lambda)\ll\lambda^{-3}$.
\end{proof}

\begin{lemma}[Rank of a constant coefficient]\label{constantpivot}
Let $B(t)$ be a rectangular matrix over $K(t)$ for a field $K$, and let
$r$ be its rank over $K(t)$. Let $L$ be the largest pole order at $t=0$
among its minors, counting the pole order of a regular minor as zero
and including the empty minor $1$. Then
\[
             \operatorname{rank}_K [t^0]B(t)\le r+L .
\]
Here $[t^0]$ takes the constant Laurent coefficient of each entry.
\end{lemma}
\begin{proof}
For example, $t^{-1}(1,t)^\top(t,1)$ has rank one, but its constant
coefficient is the two-by-two identity. A pole of order one can thus
contribute one extra rank. We bound the total contribution by following
the pivots of Gaussian elimination.

Whenever some entry has a pole, move an entry $a$ of largest pole
order $k>0$ to the upper left by row and column permutations. Split off
the pivot by the identity
\[
 \begin{pmatrix}a&b\\ c&D\end{pmatrix}
  =a\binom{1}{c/a}\begin{pmatrix}1&b/a\end{pmatrix}
       +\begin{pmatrix}0&0\\0&D-cb/a\end{pmatrix}.
\]
Every entry of $c/a$ and $b/a$ is regular at zero by the choice of $a$.
Absorbing the regular scalar $t^k a$ into the first vector writes
the first summand as $t^{-k}v(t)w(t)^\top$ with both vectors regular.
Its constant coefficient is $\sum_{i=0}^{k}v_iw_{k-i}^\top$, where
subscripts denote Taylor coefficients. Its rank is at most $k+1$.
The remaining block has rational rank one less.

Continue in that block until every entry is regular. If the successive
pivot orders are $k_1,\ldots,k_m$, the selected rows and columns give
an $m$-by-$m$ minor of the original matrix. Order them by pivot time.
Elimination on this square submatrix produces exactly the same pivots:
the update of a retained entry uses only that entry, the pivot, and the
two entries in its pivot row and column. Its determinant is therefore
the product of the pivots, up to sign. This single minor has pole
order $\sum_i k_i$, so $\sum_i k_i\le L$.

The final regular block has rational rank $r-m$. Its value at zero
has rank at most $r-m$, since every larger minor vanishes identically.
Reinsert the split-off terms in their original row and column positions
and use rank subadditivity on constant coefficients. The bound is
$(r-m)+\sum_i(k_i+1)\le r+L$, including when there were no pivots.
\end{proof}

\begin{lemma}\label{pencilrankreturn}
Fix $q=p^m$ and any finite collection $\mathcal M$ of rational matrices
of the same size over $k$. On their $\mathbb F_p$-span there is a
random linear operation $\Phi$ taking values in linear pencils over
$\mathbb F_p$. It fixes linear pencils, with $X$ renamed $Y$, and
commutes with transposition when both matrices occur. For every
$M\in\mathcal M$,
\[
     \mathbb E r(\Phi M)\le 2m\left(r(M)+2H(M)/(q-1)\right).
     \tag{*}
\]
\end{lemma}
\begin{proof}
Put $S(X,Y)=\partial_Y M(X)=\sum_iY_i\partial_{X_i}M(X)$.
Over $\mathbb F_p(u)$ the difference
$(M(X+uY)-M(X))/u$ has rank at most $2r(M)$ and graph height at most
$2H(M)$ in $X,Y$. Its value at $u=0$ is $S$.
Neither bound increases under this specialization. For height,
multiply the polynomial Pl\"ucker vector by a scalar in
$\mathbb F_p(u)$ so all its coefficients are regular at zero and at
least one is nonzero there. The resulting reduction represents the
graph of the entrywise limit. Thus
\[
                 r(S)\le 2r(M),\qquad H(S)\le 2H(M).
\]

We use finite random polynomials to evaluate the rational coefficients.
For $N\ge1$ choose $a_0,\ldots,a_{N-1}$ independently and uniformly
in $\mathbb F_q^n$ and put $A(t)=\sum_{j<N}a_jt^j$. For any nonzero
polynomial $g$ of degree $D$ in $X$, with coefficients in a field
containing $\mathbb F_q$, one has
\[
 \mathbb E\min\{N,\operatorname{ord}_{t=0}g(A(t))\}\le D/(q-1),
 \tag{**}
\]
where the order of zero is infinite. To see this, initially keep
the remaining coefficients formal. After the first $i$ digits,
substitute $X=a_0+\cdots+a_{i-1}t^{i-1}+t^i Z$ in $g$ and remove
the common power of $t$ from its coefficients in $Z$. Suppose the
reduction at $t=0$ has degree $D_i$, with $D_0=D$. On substituting
$Z=a_i+tZ'$ the additional common order $j_i$ is at most the
multiplicity of that reduction at $a_i$. Its lowest nonzero homogeneous
Taylor term survives in the coefficient of the corresponding monomial,
regardless of terms originally divisible by $t$. The new reduction
has degree at most $j_i$, since a monomial of degree $b$ in $Z'$
carries a factor $t^b$. By the grid multiplicity bound,
$\mathbb E[j_i\mid a_0,\ldots,a_{i-1}]\le D_i/q$.
Thus the expected total order removed in $N$ steps is at most
$\sum_{i=1}^N D/q^i$. Modulo $t^N$ the final substitution is
independent of $Z$. In particular
$\min(N,\operatorname{ord}_t g(A(t)))=\min(N,\sum_{i=0}^{N-1}j_i)$,
since $g(A(t)+t^N Z)\equiv g(A(t))\pmod{t^N}$. This proves $(**)$.

For each $M$ include in a finite list the denominators in $X$ of the
coefficients of $S(X,Y)$, and the coordinate $g_M(X,Y)$ of its empty
minor in its primitive graph vector. The latter is a common denominator
for all minors of $S$, of degree at most $H(S)$. Choose $N$ greater
than twice the sum of the $X$-degrees in this finite list divided by
$q-1$, and at least one. Apply $(**)$ with $Y$ formal. By a union
bound, with probability at least $1/2$ all the listed polynomials
have order less than $N$. Condition on this event. Each $S(A(t),Y)$
is now a matrix of rational functions over $\mathbb F_q(Y)(t)$ and
\[
   \mathbb E\operatorname{ord}_{t=0}g_M(A(t),Y)
             \le 2H(S)/(q-1).
\]

Let $S_0(Y)$ denote the constant coefficient at $t=0$ of
$S(A(t),Y)$. This requires only division of univariate polynomials
to finite order. Since the denominators of the coefficients of $Y_i$
are nonzero, $S_0$ is linear in $Y$ over $\mathbb F_q$. Apply Lemma~\ref{constantpivot} over $K=\mathbb F_q(Y)$ to
$B(t)=S(A(t),Y)$. Its rational rank is at most $r(S)$ because all
larger minors were identically zero before the substitution. Moreover,
$g_M(A(t),Y)$ is nonzero on the retained event and clears the
denominators of all minors of $B(t)$. Its order at zero therefore
bounds the pole order of every minor. The lemma and the preceding
expectation bound give
\[
 \mathbb E\operatorname{rank}_{\mathbb F_q(Y)}S_0
       \le r(S)+\mathbb E\operatorname{ord}_{t=0}g_M(A(t),Y)
       \le r(S)+2H(S)/(q-1).
\]

Choose one $\mathbb F_p$-linear functional
$L:\mathbb F_q\to\mathbb F_p$ fixing $1$, and apply it to the
coefficients of $S_0$. This increases rank by at most $m$. Indeed
extend $L$ linearly over $\mathbb F_p(Y)$ and expand the first vector
of each outer product on a basis of $\mathbb F_q(Y)$ over
$\mathbb F_p(Y)$. This defines $\Phi$. For a linear pencil the
directional derivative is just $M(Y)$, independent of $X$, so
$\Phi M=M(Y)$. The two height and rank bounds for $S$ prove $(*)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{pencilrank}]
Begin with odd symmetric pencils. Apply
Lemma~\ref{pencilrankheight} with parameter $\lambda$, then
Lemma~\ref{pencilrankreturn} to the finite list of $P_h,Q_h$,
their differences and the additive defects of $Q$. Write
$Q^*_h=\Phi Q_h$. The expected mean rank of its defects is at most
\[
  2m\big(C_0\lambda+2F(\lambda)/(p^m-1)\big)r_0 .
\]
Its expected mean distance from $P$ is
$O(m F(\lambda)(1+1/(p^m-1))r_0)$.
Since $F$ grows polynomially, choose
$m=O(1+\log(1/\lambda))$ with $2F(\lambda)/(p^m-1)\le\lambda$,
uniformly for $p\ge5$. Taking $\lambda$ sufficiently small now
makes the displayed coefficient less than $1/8$. One common choice
of $\Phi$ then gives defect at most $r_0/2$ and distance $O(r_0)$,
by averaging the two bounds. It preserves oddness, symmetry and
linearity in the side variables. Iterate until the mean defect is
less than $|G|^{-2}$, when all defects vanish. The total distance is
$O(r_0)$ by the geometric sum. The reduction to odd symmetric matrices
in Lemma~\ref{meanrank} preserves linear pencils, and
Lemma~\ref{pencilrankcompare} gives the assertion for numerical ranks.
\end{proof}

\begin{corollary}\label{several-side}
Lemma~\ref{pencilrank} also holds for matrices whose entries are multilinear in $d$ blocks of side variables. The constants may depend on $d$.
\end{corollary}
\begin{proof}
The graph height of a polynomial matrix of total degree at most $d$ is at most $d$ times its rational rank. The exterior-power calculation in Lemma~\ref{pencilrankheight} gives $H(PN),H(NP)\le 2H(N)+d\,r(N)$ for an input matrix $P$ of this degree. These are the two degree estimates on the input in that lemma. It follows that the same contraction has height cost $O_d(\lambda^{-3}r_0)$.

In Lemma~\ref{pencilrankreturn} differentiate once in each block $X_i$, along a new formal direction $Y_i$. Each directional derivative at most doubles rational rank and graph height by the same difference-quotient argument. The resulting matrix is multilinear in the $Y_i$. Its coefficients as a polynomial in those variables have denominators depending only on the original $X_i$. Apply the polynomial-arc construction to the $X_i$ together. The constant coefficient and the field projection yield a multilinear matrix over $\F$ of expected rank at most
\[
       2^d m\big(r(M)+2H(M)/(p^m-1)\big).
\]
The operation fixes every input multilinear matrix, since its mixed derivative is the original matrix evaluated at $(Y_1,\ldots,Y_d)$. For fixed $d$ the choice of $m$ and $\lambda$ and the iteration from Lemma~\ref{pencilrank} therefore apply. For the numerical comparison specialize one block at a time. Keeping the other blocks as indeterminates, the chosen block is a linear pencil over a field containing $\F$. The multiplicity proof in Lemma~\ref{pencilrankcompare} shows that each specialization to a uniform point has conditional expected rank at least $1-1/p$ times the preceding rank. The mean rank after all specializations is thus at least $(1-1/p)^d$ times the rational rank.
\end{proof}

\end{document}